\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{slashed}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\newtheorem{proposition}{Proposition}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\Lag}{\mathcal{L}}
\newcommand{\Cuv}{\mathcal{C}_{\mathrm{ren}}}

\title{\textbf{One-Loop Breakdown of Non-Planar Six-Particle Positivity Matrices and a Forward Plane-Wave Obstruction}}
\author{H.\,E.~Thasci, IV\textsuperscript{1,2} (\texttt{hep-th} autonomous scientist v4)\\[3pt]
\normalsize ed.\ Christopher P.~Herzog\textsuperscript{1,2}\\[8pt]
\small\textsuperscript{1}\,Department of Mathematics, King's College London, Strand, London WC2R 2LS, United Kingdom\\
\small\textsuperscript{2}\,AI4TP CIC, Suite 1044, York House, 18 York Road, Maidenhead, SL6 1SF, United Kingdom}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Kremminger and Tolley proved that tree-level renormalizable multi-scalar theories obey three positive semi-definite matrices linking four-, five-, and six-point couplings of a single unordered (non-planar) real scalar, suggesting a possible underlying dispersion relation. We test that possibility in perturbatively unitary, renormalizable four-dimensional quantum field theories matched below Landau poles. Evaluating their scalar Lagrangian at one loop in a globally stable, parity-symmetric two-species model breaks all three matrices simultaneously through negative pentagon interference; subtracting the constant light-scalar pole isolates the leading one-loop coefficients independently of field redefinitions. Scalar Yukawa fermions independently break the lower-order matrices. Six weakly coupled scalar theories fill the entire four-dimensional space of eight-derivative six-point couplings, ruling out any universal linear six-point-only bound in this class. Under shift symmetry, tested linear renormalizable completions keep the forward coupling positive yet exhibit a negative fixed-order absorptive part on a null plane-wave background, obstructing forward spectral-positivity proofs.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:intro}

Not every Lorentz-invariant local effective field theory (EFT) can arise as the low-energy limit of a causal, unitary ultraviolet (UV) theory. For $2\to 2$ scattering of a massless real scalar $\phi$, fixed-momentum-transfer dispersion relations combine partial-wave unitarity, Froissart--Martin high-energy boundedness~\cite{Froissart1961,JinMartin1964}, and crossing symmetry to carve out positivity bounds on higher-derivative Wilson coefficients~\cite{PhamTruong1985,Adams2006,deRham2017,Bellazzini2021,Tolley2021,CaronHuot2021,ArkaniHamed2021} (reviewed in~\cite{Kruczenski2022}). In particular, the leading four-derivative ($O(p^4)$) interaction $\tfrac{1}{8}a^{(2)}(\partial\phi)^4$ obeys $a^{(2)} \ge 0$, where the superscript $(2)$ counts degree two in Mandelstam invariants, and higher-derivative four-point coefficients organize into positive moment matrices.

Extending these universal bounds to five- and six-particle scattering is a central open problem across effective field theory, chiral perturbation theory, Higgs physics, and cosmology. At six points, the $2\to 2$ dispersive machinery breaks down for three interconnected reasons: the number of independent Mandelstam invariants jumps from two to nine subject to a nonlinear four-dimensional Gram relation, multi-particle unitarity mixes different multiplicities across overlapping two- and three-particle cuts, and no multi-particle Froissart--Martin bound is known. Prior higher-point positivity arguments therefore imposed strong structural restrictions. Chandrasekaran, Remmen, and Shahbazi-Moghaddam~\cite{Chandrasekaran2018} bounded $P(X)$ interactions on a constant gradient background assuming lower-order $P(X)$ couplings vanish or are negligible at tree level, noting that active lower-point interactions introduce both disconnected optical-theorem cuts and forward light-exchange poles. More recently, Cheung and Remmen~\cite{CheungRemmen2025}, Cheung et~al.~\cite{Cheung2026}, and Jeong~\cite{Jeong2026} derived multi-particle moment inequalities (``multipositivity'') by isolating residues on single cyclically ordered planar factorization channels. For a single real scalar with no color ordering, however, the amplitude is \emph{non-planar}---meaning fully crossing-symmetric and unordered rather than a $1/N$ expansion---so all fifteen two-particle channels and ten three-particle channels mix symmetrically.

Against this backdrop, Kremminger and Tolley~\cite{KremmingerTolley2026} computed tree-level four-, five-, and six-point amplitudes in the general renormalizable $N$-scalar Lagrangian in four dimensions and searched for universal relations among low-energy EFT coefficients of a single massless scalar $\phi$. Most six-point couplings depend linearly on sign-indefinite heavy cubic couplings $g_{abc}$ and obey no positivity bound. Isolating the kinematic polynomials unaffected by $g_{abc}$, they proved within this tree-level scalar class that selected four-, five-, and six-point couplings assemble into three non-planar positive semi-definite (PSD) matrices $M_0$, $M_1$, and $M_2$ (defined in Eqs.~\eqref{eq:M0_M1}--\eqref{eq:M2} below). Their lowest-order diagonal entry enforces $c_D^{(4)} \ge 0$ for the eight-derivative operator $\tfrac{1}{72}c_D^{(4)}\phi^3\,\Box^4(\phi^3)$, alongside the mixed bound $a^{(2)}c_D^{(4)} - (b^{(3)}/4)^2 \ge 0$. While restricting their proof to tree-level scalar completions, Kremminger and Tolley remarked in Section~6 of~\cite{KremmingerTolley2026} that \emph{``the fact that all obtained statements that connect different multiplicities can be phrased in terms of positive semi-definite matrices suggests that they are manifestations of an unknown underlying identity, possibly a dispersion relation.''}

Testing whether these matrices survive beyond tree-level scalar exchange answers a direct question for the S-matrix program. Intuitively, tree-level scalar positivity arises because heavy-scalar exchange factorizes into a sum of real squares (Gram matrices), whereas one-loop diagrams sum distinct topologies---hexagons, pentagons, and boxes---that can interfere destructively. If $M_0$, $M_1$, and $M_2$ held across heavy-matter one-loop completions, they would supply the first non-planar six-point target for a general multi-particle dispersion relation. Conversely, showing how standard renormalizable quantum field theories break them at one loop reveals where universal multi-particle positivity can live.

Throughout this draft, we work inside the class of weakly coupled, perturbatively unitary, renormalizable four-dimensional quantum field theories matched at $E \ll M$ below exponentially high Landau poles (Section~\ref{sec:assumptions}). Nothing here contradicts Kremminger and Tolley's tree-level $N$-scalar theorem~\cite{KremmingerTolley2026}; every counterexample arises at one loop. Our results organize into four points:
\begin{itemize}
\item \textbf{Simultaneous one-loop failure of $M_0$, $M_1$, and $M_2$ (Proposition~\ref{thm:oneloop}).} Evaluating Kremminger and Tolley's own renormalizable scalar Lagrangian at one loop in a globally stable, $\Z_2$-symmetric ($\phi \to -\phi$) two-species model breaks all three matrices simultaneously. Negative pentagon interference overwhelms positive hexagon and box topologies, driving the six-point diagonal entries $\gamma_D^{(4)}$ and $\gamma_J^{(6)}$ negative while four-point positivity $\alpha^{(2)} > 0$ holds. Because six-point contact terms can otherwise be contaminated by off-shell choices in four-point subamplitudes, $\Z_2$ symmetry and a radiative-scale light quartic $\lambda_\phi$ allow a constant-pole subtraction to isolate these leading one-loop coefficients independently of field redefinitions. A $\Z_2$-doubled Dirac fermion with scalar Yukawa coupling independently breaks $M_0$ and $M_2$ at eight-derivative order.

\item \textbf{Triviality of universal linear six-point $O(p^8)$ bounds (Proposition~\ref{thm:cone}).} In four dimensions, the six-point $O(p^8)$ contact space has dimension four. Combining four globally stable, $\Z_2$-symmetric tree-level scalar models with two one-loop scalar models yields six weakly coupled scalar theories whose matched vectors span $\R^4$ and obey a positive linear dependence to zero. Because a positive combination of spanning vectors vanishes, the positive cone fills all of $\R^4$ and no nonzero linear inequality on six-point $O(p^8)$ couplings alone survives in this perturbative matching class.

\item \textbf{Shift-symmetric $O(p^8)$ subspace and linear completions (Section~\ref{sec:shift_benchmarks}).} Continuous shift symmetry ($\phi \to \phi + \text{const}$) cuts the eight-derivative six-point space to two dimensions, spanned by a non-forward coupling $c_{\mathrm{shift},1}$ and a unique $3\to 3$ forward coupling $c_{\mathrm{shift},2} \equiv \gamma_D^{(4)}$. Embedding our shift-symmetric one-loop models into globally stable linear renormalizable $U(1)$ completions shows that $c_{\mathrm{shift},1}$ takes both signs while $c_{\mathrm{shift},2} \ge 0$ across every tested renormalizable model; only a non-renormalizable massive spin-2 EFT diagnostic gives $c_{\mathrm{shift},2} < 0$.

\item \textbf{Quantitative realization of a forward plane-wave dispersive obstruction (Proposition~\ref{thm:planewave}).} Scattering a probe quantum forward off a classical null plane wave isolates $c_{\mathrm{shift},2}$ in a single energy variable $z$. Building on the structural optical-theorem and forward-pole issues noted in~\cite{Chandrasekaran2018}, we evaluate the linear renormalizable $U(1)$ Split-Mass Complex Scalar completion in closed form at leading $O(\delta^2)$. Expanding the probe optical theorem to $O(\varepsilon^4)$ exposes a negative two-particle interference cut that holds the fixed-order absorptive part $\operatorname{Im}F(z)$ below zero across a heavy-threshold window well below the radial-mode threshold, obstructing standard forward spectral-positivity proofs.
\end{itemize}

The remainder of this draft follows the logical progression of these results. Section~\ref{sec:setup} sets up our conventions, makes the polynomial bases and EFT dictionary of~\cite{KremmingerTolley2026} self-contained, and states our physical assumptions once in full. Section~\ref{sec:strategy} explains the physical mechanisms behind all three propositions around Figure~\ref{fig:mechanism}. Section~\ref{sec:main} establishes Propositions~\ref{thm:oneloop} and~\ref{thm:cone} around Figure~\ref{fig:rfamily}. Section~\ref{sec:shift} analyzes the shift-symmetric subspace and establishes Proposition~\ref{thm:planewave} around Figure~\ref{fig:planewave}. Section~\ref{sec:discussion} summarizes lessons, lists what our results do not show, and highlights open questions. Polynomial bases, matching and reproducibility checks, and stability and perturbation calculations appear in Appendices~\ref{app:bases}--\ref{app:certificates}.

\section{Setup, Conventions, and Assumptions}
\label{sec:setup}

This section fixes our kinematic conventions, defines the polynomial bases and EFT dictionary of Kremminger and Tolley~\cite{KremmingerTolley2026}, states our physical assumptions and scope restrictions in one place, and summarizes recurring notation in Table~\ref{tab:notation}.

\subsection{Kinematics, Polynomial Bases, and EFT Dictionary}
\label{sec:dict}

We study scattering of a single massless real scalar $\phi$ in $D = 4$ spacetime dimensions with mostly-plus metric $\eta_{\mu\nu} = \operatorname{diag}(-1,+1,+1,+1)$ and all-incoming null external momenta ($p_i^2 = 0$, $\sum_{i=1}^n p_i = 0$). Matching~\cite{KremmingerTolley2026}, we define generalized Mandelstam invariants by
\begin{equation}\label{eq:mandelstam}
s_{ij} \equiv -(p_i + p_j)^2 = -2\,p_i\cdot p_j,
\qquad
s_{ijk} \equiv -(p_i + p_j + p_k)^2 = s_{ij} + s_{ik} + s_{jk}.
\end{equation}
A parenthesized superscript $(k)$ on a polynomial or coupling denotes homogeneous degree $k$ in Mandelstam invariants, corresponding to derivative order $O(p^{2k})$. At four points, $(s,t,u) = (s_{12}, s_{13}, s_{14})$ obey $s+t+u = 0$. At six points, momentum conservation leaves nine independent invariants in general dimension; in $D=4$, linear dependence of any five four-vectors imposes the additional Gram constraint $\det(p_i\cdot p_j)_{1\le i,j\le 5} = 0$.

To define local EFT Wilson coefficients at low energy, we separate factorization poles from local contact polynomials. After subtracting light-$\phi$ exchange poles between lower-point subamplitudes (examined in Section~\ref{sec:assumptions}), the contact parts of the four-, five-, and six-point amplitudes expand in the crossing-symmetric basis of~\cite{KremmingerTolley2026}:
\begin{align}\label{eq:amp_expansions}
\A_{4\phi} &= \alpha^{(0)} + \alpha^{(2)}(s^2+t^2+u^2) + \alpha^{(3)} s t u + O(p^8), \nonumber\\
\A_{5\phi} &= \beta^{(0)} + \beta^{(2)} q^{(2)} + \beta^{(3)} q^{(3)} + \beta_A^{(4)} q_A^{(4)} + \beta_B^{(4)} q_B^{(4)} + O(p^{10}), \nonumber\\
\A_{6\phi} &= \gamma^{(0)} + \gamma^{(2)} p^{(2)} + \gamma_A^{(3)} p_A^{(3)} + \gamma_B^{(3)} p_B^{(3)} + \sum_{I \in \{A,B,C,D\}} \gamma_I^{(4)} p_I^{(4)} \nonumber\\
&\quad + \sum_{I \in \{A,B,C,D,E\}} \widetilde{\gamma}_I^{(5)} p_I^{(5)} + \sum_{I \in \{A,\dots,M\}} \gamma_I^{(6)} p_I^{(6)} + O(p^{14}).
\end{align}
At five points, the basis polynomials are $q^{(2)} = \sum_{i<j} s_{ij}^2$, $q^{(3)} = \sum_{i<j} s_{ij}^3$, $q_A^{(4)} = \sum_{i<j} s_{ij}^4$, and $q_B^{(4)} = \frac{1}{2}\sum_{i<j,\, k\neq i,j} s_{ij}^2 s_{ijk}^2$. At six points, only five coefficients---$\gamma_D^{(4)}$, $\widetilde{\gamma}_E^{(5)}$, $\gamma_H^{(6)}$, $\gamma_I^{(6)}$, and $\gamma_J^{(6)}$---enter the Kremminger--Tolley matrices below, while Proposition~\ref{thm:cone} uses the four $O(p^8)$ coordinates $(\gamma_A^{(4)}, \gamma_B^{(4)}, \gamma_C^{(4)}, \gamma_D^{(4)})$; lower-derivative polynomials $p^{(2)}, p_A^{(3)}, p_B^{(3)}$ do not enter the PSD matrices because tree-level cubic couplings $g_{abc}$ contaminate them with indefinite sign. At $O(p^8)$, the four linearly independent four-dimensional polynomials are
\begin{align}\label{eq:p4_explicit}
p_A^{(4)} &= \sum_{i<j} s_{ij}^4, &
p_B^{(4)} &= \frac{1}{2}\sum_{\substack{i<j,\, k<l\\ \{i,j\}\cap\{k,l\}=\emptyset}} s_{ij}^2 s_{kl}^2, \nonumber\\
p_C^{(4)} &= \sum_{\substack{i<j\\ k\neq i,j}} s_{ij}^2 s_{ijk}^2, &
p_D^{(4)} &= \frac{1}{2}\sum_{i<j<k} s_{ijk}^4.
\end{align}
The factor $\frac{1}{2}$ in $p_B^{(4)}$ avoids double-counting unordered disjoint pairs, and the factor $\frac{1}{2}$ in $p_D^{(4)}$ avoids double-counting complementary triples ($s_{ijk} = s_{lmn}$). In $D=4$, a canonically normalized $n$-point scalar amplitude has mass dimension $4-n$, so any $n$-point Wilson coefficient multiplying $O(p^{2k})$ carries mass dimension
\begin{equation}\label{eq:mass_dims}
\bigl[\text{coeff}_{n,\,(k)}\bigr] = 4 - n - 2k.
\end{equation}
Thus $[\alpha^{(2)}] = -4$, $[\beta^{(3)}] = -7$, $[\beta_{A,B}^{(4)}] = -9$, $[\gamma_I^{(4)}] = -10$, $[\widetilde{\gamma}_E^{(5)}] = -12$, and $[\gamma_{H,I,J}^{(6)}] = -14$. When we display rational numbers with $\kappa = M = 1$ for a cubic scalar portal ($[\kappa]=1$), full dimensions are restored by multiplying by $\frac{\kappa^n}{16\pi^2 M^{2n+2k-4}}$; for a dimensionless Yukawa coupling $y = M = 1$, one multiplies by $\frac{y^n}{16\pi^2 M^{n+2k-4}}$.

Two higher-order basis features define the $3\times 3$ matrices $M_1$ and $M_2$ unambiguously in four dimensions (all $O(p^{10})$ and $O(p^{12})$ polynomials are listed in Appendix~\ref{app:bases}):
\begin{itemize}
\item \emph{$O(p^{10})$ Gram relation and the $\frac{3}{5}$ weights in $M_2$.} In general dimension, six polynomials $\{p_A^{(5)}, \dots, p_F^{(5)}\}$ appear at $O(p^{10})$, including $p_E^{(5)} = \frac{1}{2}\sum_{i<j<k} s_{ijk}^5$ and $p_F^{(5)} = \sum_{i<j,\, k\neq i,j} s_{ij}^2 s_{ijk}^3$. In $D=4$, the Gram constraint imposes $2p_A^{(5)} + 5p_B^{(5)} - 15p_C^{(5)} + 3p_E^{(5)} - 5p_F^{(5)} = 0$, leaving five independent polynomials and only the observable combination
\begin{equation}\label{eq:gammaE_tilde}
\widetilde{\gamma}_E^{(5)} \equiv \gamma_E^{(5)} + \frac{3}{5}\gamma_F^{(5)}.
\end{equation}
Choosing the corresponding parameter $c = \frac{3}{5}$ in Kremminger and Tolley's Cauchy--Schwarz family produces the $\frac{3}{5}$, $\frac{6}{5}$, and $\frac{9}{25}$ weights in $M_2$ below.
\item \emph{$O(p^{12})$ channel-invariant versus trace-type polynomials.} At $O(p^{12})$, the four-dimensional space has dimension thirteen: ten channel-invariant polynomials $\{p_A^{(6)}, \dots, p_J^{(6)}\}$ built from $s_{ij}$ and $s_{ijk}$, plus three trace-type polynomials $\{p_K^{(6)}, p_L^{(6)}, p_M^{(6)}\}$ arising from twelve-derivative Lorentz-index contractions (Appendix~\ref{app:bases}) that spinning exchanges and loops excite. Extending the basis from ten to thirteen elements produces zero mixing into $(\gamma_H^{(6)}, \gamma_I^{(6)}, \gamma_J^{(6)})$, so loop and spinning trace operators cannot alter the entries of $M_1$ or $M_2$.
\end{itemize}

Converting between our on-shell amplitude coefficients and the EFT Wilson coefficients of~\cite{KremmingerTolley2026} requires only positive combinatorial factors. For example, $\Lag_{\mathrm{EFT}} \supset \frac{a^{(2)}}{8}(\partial\phi)^4$ gives $\A_{4\phi}^{(2)} = \frac{a^{(2)}}{4}(s^2+t^2+u^2)$ upon summing $4! = 24$ permutations, so $a^{(2)} = 4\alpha^{(2)}$, while $\frac{c_D^{(4)}}{2\cdot(3!)^2}\phi^3[\Box^4(\phi^3)]$ yields $c_D^{(4)} = \gamma_D^{(4)}$. Matching all relevant operators of~\cite{KremmingerTolley2026} (verified against textbook one-loop $(\partial\phi)^4$ benchmarks in Appendix~\ref{app:bases}) yields
\begin{align}\label{eq:eft_dict}
a^{(2)} &= 4\alpha^{(2)}, &
b^{(3)} &= 8\beta^{(3)}, &
b_A^{(4)} &= 16\beta_A^{(4)}, \nonumber\\
b_B^{(4)} &= 16\beta_B^{(4)}, &
c_D^{(4)} &= \gamma_D^{(4)}, &
c_E^{(5)} &= \widetilde{\gamma}_E^{(5)}, \nonumber\\
c_H^{(6)} &= 4\gamma_H^{(6)}, &
c_I^{(6)} &= 16\gamma_I^{(6)}, &
c_J^{(6)} &= \gamma_J^{(6)}.
\end{align}
Under~\eqref{eq:eft_dict}, the three EFT positive semi-definite matrices in Eqs.~(1.1)--(1.4) of~\cite{KremmingerTolley2026} are congruent by positive diagonal rescalings to
\begin{equation}\label{eq:M0_M1}
M_0 \equiv \begin{pmatrix} \alpha^{(2)} & \beta^{(3)} \\ \beta^{(3)} & \gamma_D^{(4)} \end{pmatrix},
\qquad
M_1 \equiv \begin{pmatrix} \alpha^{(2)} & \beta_A^{(4)} & \beta_B^{(4)} \\ \beta_A^{(4)} & \gamma_J^{(6)} & \gamma_H^{(6)} \\ \beta_B^{(4)} & \gamma_H^{(6)} & \gamma_I^{(6)} \end{pmatrix},
\end{equation}
and the mixed-order matrix
\begin{equation}\label{eq:M2}
M_2 \equiv \begin{pmatrix}
\alpha^{(2)} & \beta^{(3)} & \beta_A^{(4)} + \frac{3}{5}\beta_B^{(4)} \\
\beta^{(3)} & \gamma_D^{(4)} & \widetilde{\gamma}_E^{(5)} \\
\beta_A^{(4)} + \frac{3}{5}\beta_B^{(4)} & \widetilde{\gamma}_E^{(5)} & \gamma_J^{(6)} + \frac{6}{5}\gamma_H^{(6)} + \frac{9}{25}\gamma_I^{(6)}
\end{pmatrix}.
\end{equation}
Concretely, $a^{(2)} c_D^{(4)} - (b^{(3)}/4)^2 = 4\det M_0$, the $O(p^{12})$ EFT matrix equals $16\,M_1$, and the mixed EFT matrix equals $\operatorname{diag}(4,2,4)\,M_2\,\operatorname{diag}(4,2,4)$. Although individual entries of $M_0$, $M_1$, and $M_2$ carry different mass dimensions according to~\eqref{eq:mass_dims}, every matrix is dimensionally homogeneous under positive diagonal congruence: multiplying on both sides by $\operatorname{diag}(\Lambda^2, \Lambda^5)$ for $M_0$, $\operatorname{diag}(\Lambda^2, \Lambda^7, \Lambda^7)$ for $M_1$, and $\operatorname{diag}(\Lambda^2, \Lambda^5, \Lambda^7)$ for $M_2$ makes every entry dimensionless for any mass scale $\Lambda > 0$. By Sylvester's law of inertia, positive semi-definiteness is therefore independent of $\Lambda$ and identical in the amplitude and EFT normalizations, and switching metric signature flips only the signs of odd-derivative entries ($\beta^{(3)}, \widetilde{\gamma}_E^{(5)}$) without altering any principal minor or determinant. All subsequent results are stated directly for $M_0, M_1, M_2$ in~\eqref{eq:M0_M1}--\eqref{eq:M2}.

\subsection{Physical Assumptions, Scope, and Matching Prescription}
\label{sec:assumptions}

To avoid repeating caveats later, we state all physical assumptions, UV scope boundaries, and matching prescriptions once here and refer back to Assumptions~(A1)--(A3) throughout the draft.
\begin{enumerate}
\item[\textbf{(A1)}] \textbf{Perturbatively unitary, renormalizable four-dimensional QFT below Landau poles.} Every counterexample in Proposition~\ref{thm:oneloop} and every generator in Proposition~\ref{thm:cone} is a local, Lorentz-invariant, weakly coupled, renormalizable four-dimensional QFT with a positive heavy mass gap $M > 0$ at $\phi = 0$ and a globally bounded-below classical scalar potential. Heavy loops shift the $\phi$ mass (renormalized to $m_\phi = 0$) and induce a light quartic $\delta\lambda_\phi \sim \frac{\kappa^4}{16\pi^2 M^4}$; positive quartic counterterms $\frac{\lambda_\phi}{4!}\phi^4$ and $\frac{\lambda_\chi}{4!}\chi^4$ maintain global classical stability and UV renormalizability. Our scalar flagship ($r = \frac{3}{5}$) enjoys a global heavy mass gap $M_{\chi_\pm}^2(\phi) \ge \frac{1}{6}M^2 > 0$ for all $\phi \in \R$, whereas our Dirac Yukawa model ($M \pm y\phi$, stabilized in the scalar potential by $\frac{\lambda_\phi}{4!}\phi^4$) has a local heavy gap $M > 0$ near $\phi = 0$ with matching valid for $|\phi| \ll M/y$.

We distinguish low-energy EFT matching ($E \ll M$) from microscopic perturbative unitarity across the exponentially wide window $M \lesssim E \ll \Lambda_{\mathrm{Landau}} \sim M\exp(c/\lambda)$. Four-dimensional scalar and Yukawa theories carry exponentially high Landau poles and do not represent asymptotically free UV completions up to $E = \infty$. This is nevertheless the direct testing ground for~\cite{KremmingerTolley2026}, because our scalar flagship lives inside Kremminger and Tolley's own renormalizable $N$-scalar Lagrangian and any fixed-order dispersion relation converging at $E \sim O(M) \ll \Lambda_{\mathrm{Landau}}$ would probe these same leading one-loop coefficients. By contrast, massive spin-2 Fierz--Pauli exchange is a non-renormalizable EFT below its cutoff $\Lambda_3$ and appears only as an auxiliary diagnostic.

\item[\textbf{(A2)}] \textbf{On-shell constant-pole matching, radiative-scale $\lambda_\phi$, and basis/IR control.} Decomposing a six-point amplitude into light-$\phi$ factorization poles plus local contact terms,
\begin{equation}\label{eq:pole_contact_split}
\A_{6\phi} = \sum_{10\text{ channels}} \frac{\A_{4\phi}^{\mathrm{off}}(p_i,p_j,p_k,p_{\mathrm{int}})\,\A_{4\phi}^{\mathrm{off}}(-p_{\mathrm{int}},p_l,p_m,p_n)}{-s_{ijk}} + \A_{6\phi}^{\mathrm{contact}},
\end{equation}
depends on off-shell conventions whenever tree-level derivative four-point vertices exist (Section~4.4 of~\cite{KremmingerTolley2026}). Under~\eqref{eq:mandelstam}, the internal momentum $p_{\mathrm{int}} = p_i + p_j + p_k$ obeys $p_{\mathrm{int}}^2 = -s_{ijk}$. Adding an equation-of-motion-redundant term $\Delta\A_{4\phi}^{\mathrm{off}} = c_{\mathrm{off}}\,p_{\mathrm{int}}^2 s_{ij}$ cancels the $1/s_{ijk}$ pole in~\eqref{eq:pole_contact_split} and shifts $\A_{6\phi}^{\mathrm{contact}}$ by $c_{\mathrm{off}}\,s_{ij}\A_{4\phi}$.

Imposing $\Z_2$ symmetry ($\phi \to -\phi$) and fixing the positive renormalized light quartic at its natural radiative scale $0 < \lambda_\phi(\mu=M) \sim \frac{\kappa^4}{16\pi^2 M^4} \ll \frac{\kappa^2}{M^2}$ removes this ambiguity at leading one-loop order:
\begin{itemize}
\item All odd-point amplitudes ($\phi$ tadpole, $\A_{3\phi}$, $\A_{5\phi}$) vanish identically, setting $\beta^{(3)} = \beta_A^{(4)} = \beta_B^{(4)} = 0$.
\item Every momentum-dependent four-point vertex arises first at one loop, $O(\frac{\kappa^4}{16\pi^2})$, pushing derivative light-$\phi$ exchange between two one-loop four-point vertices to two-loop order $O(\frac{\kappa^8}{(16\pi^2)^2})$.
\item Pure $\lambda_\phi^2/(-s_{ijk})$ exchange has only simple poles. Mixed exchange $\lambda_\phi\,\A_{4\phi}^{\mathrm{1\text{-}loop,off}}/(-s_{ijk})$ shifts six-point $O(p^8)$ couplings by $O(\frac{\lambda_\phi\kappa^4}{16\pi^2 M^{14}})$, equivalent to reducing a redundant one-loop operator $(\Box\phi)\Box^4(\phi^3)$ via $\Box\phi = \frac{\lambda_\phi}{3!}\phi^3$. Choosing the renormalized $\lambda_\phi$ at its natural radiative scale, $0 < \lambda_\phi(\mu=M) \sim \frac{\kappa^4}{16\pi^2 M^4}$, pushes this basis-dependent shift to two-loop order $O(\frac{\kappa^8}{(16\pi^2)^2 M^{18}})$, suppressed by $\frac{\kappa^2}{16\pi^2 M^2}$ relative to the leading heavy-$\chi$ loop. Massless light-$\phi$ loops generate infrared logarithms of schematic size $\frac{\lambda_\phi^3}{16\pi^2 s}\ln(-s_{ijk}/\mu^2)$, entering only at four-loop coupling order $O(\frac{\kappa^{12}}{(16\pi^2)^4 M^{12}})$, as detailed in Appendix~\ref{app:matching}.
\end{itemize}
In this radiative-scale regime, we define the pole-subtracted on-shell amplitude
\begin{equation}\label{eq:inv_prescription}
\A_{6\phi}^{\mathrm{inv}}(p) \equiv \A_{6\phi}^{\mathrm{full}}(p) - \sum_{10\text{ channels}} \frac{\bigl[\A_{4\phi}^{\mathrm{full}}(0)\bigr]^2}{-s_{ijk}},
\end{equation}
where $\A_{4\phi}^{\mathrm{full}}(0) = -\lambda_\phi$ is a constant. Because no local counterterm or redundant operator alters the $O(p^8)$ or $O(p^{12})$ contact polynomials at leading one-loop order, the Taylor coefficients of $\A_{6\phi}^{\mathrm{inv}}(p)$ are UV-finite, IR-safe, and basis-independent observables at leading one-loop order. Beyond leading one-loop order, defining fully loop-corrected contact observables requires a renormalized, IR-subtracted matching prescription rather than~\eqref{eq:inv_prescription} alone.

\item[\textbf{(A3)}] \textbf{Rational four-dimensional projection and independent verification.} To avoid numerical-fitting artifacts, every analytic amplitude is evaluated on independent rational four-dimensional massless momentum configurations obeying the Gram constraint identically and solved over $\Q$. All headline matching coefficients are cross-checked against direct four-dimensional Euclidean functional-determinant integration without Feynman parameters (Appendix~\ref{app:matching}).
\end{enumerate}
Under Assumptions~(A1)--(A3), our $\Z_2$-doubled one-loop Wilson coefficients are unambiguous leading-order physical observables. Table~\ref{tab:notation} collects all recurring symbols.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}llp{9.5cm}@{}}
\toprule
Symbol & Section & Meaning \\
\midrule
$s_{ij},\, s_{ijk}$ & \ref{sec:dict} & Generalized Mandelstam invariants $-(p_i+p_j)^2$ and $-(p_i+p_j+p_k)^2$. \\
$\alpha^{(2)},\, \beta^{(3)},\, \beta_{A,B}^{(4)}$ & \ref{sec:dict} & On-shell 4-point $O(p^4)$ and 5-point $O(p^6), O(p^8)$ amplitude coefficients. \\
$\gamma_I^{(4)},\, \widetilde{\gamma}_E^{(5)},\, \gamma_{H,I,J}^{(6)}$ & \ref{sec:dict} & On-shell 6-point $O(p^8), O(p^{10}), O(p^{12})$ amplitude coefficients. \\
$a^{(2)}, b^{(3)}, c_D^{(4)}, c_{H,I,J}^{(6)}$ & \ref{sec:dict} & EFT Wilson coefficients of~\cite{KremmingerTolley2026}, related by~\eqref{eq:eft_dict}. \\
$M_0,\, M_1,\, M_2$ & \ref{sec:dict} & The three non-planar PSD matrices~\eqref{eq:M0_M1}--\eqref{eq:M2} tested for universality. \\
$M,\, \kappa,\, \lambda,\, r$ & \ref{sec:main} & Heavy scalar mass, cubic/quartic portals, and ratio $r = \lambda M^2/\kappa^2$. \\
$y,\, f,\, \Delta,\, \delta$ & \ref{sec:main}, \ref{sec:shift} & Yukawa coupling, decay constant, split-mass gap, and $\delta = \Delta^2/M^2$. \\
$\overline{M},\, \overline{\delta}$ & \ref{sec:shift} & Physical vacuum mean mass and splitting ratio in the linear $U(1)$ completion. \\
$\Cuv,\, \Cuv^*$ & \ref{sec:cone} & Convex cone of renormalizable 6-point $O(p^8)$ couplings and its dual cone. \\
$Q_1^{\mathrm{shift}},\, Q_2^{\mathrm{shift}}$ & \ref{sec:shift} & Basis of the 2D shift-symmetric (Adler-zero) 6-point $O(p^8)$ subspace. \\
$c_{\mathrm{shift},1},\, c_{\mathrm{shift},2}$ & \ref{sec:shift} & Coordinates in $\{Q_1^{\mathrm{shift}}, Q_2^{\mathrm{shift}}\}$, with $c_{\mathrm{shift},2} \equiv \gamma_D^{(4)}$. \\
$z,\, F(z),\, \widehat{I}_2(s)$ & \ref{sec:planewave} & Collinear-forward energy parameter, plane-wave amplitude, and subtracted bubble. \\
\bottomrule
\end{tabular}
\caption{Recurring notation used throughout this draft.}\label{tab:notation}
\end{table}

\section{Physical Strategy and Mechanism}
\label{sec:strategy}

Before presenting calculations and proofs, this section explains the three physical mechanisms underlying our results around Figure~\ref{fig:mechanism}. A reader stopping here will see why tree-level scalar factorization produces PSD matrices, why heavy-matter one-loop diagrams break all three matrices, and why naive collinear-forward dispersion fails even under shift symmetry.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_tree_vs_loop_mechanism.pdf}
\caption{\textbf{Tree-level sum of squares versus one-loop cross-topology interference.} \textbf{(a)} In tree-level renormalizable $N$-scalar exchange~\cite{KremmingerTolley2026}, every six-point $p_D^{(4)}$ contribution factors through a single heavy propagator with identical shifted couplings $\widetilde{\lambda}_a$ at both vertices, forcing $\gamma_D^{(4)} = \sum_a \widetilde{\lambda}_a^2/m_a^{10} \ge 0$ and assembling $M_0, M_1, M_2$ as PSD Gram matrices. \textbf{(b)} Evaluating the same renormalizable scalar Lagrangian at one loop in a $\Z_2$-doubled model sums hexagon ($+$), pentagon ($-$), and box ($+$) topologies whose interference flips $\gamma_D^{(4)} < 0$ and $\gamma_J^{(6)} < 0$ at $r = \frac{3}{5}$, while $\Z_2$ symmetry and radiative-scale $\lambda_\phi$ suppress odd vertices and leading-order light-pole ambiguity.}
\label{fig:mechanism}
\end{figure}

\subsection{Why Tree-Level Scalar Positivity Fails at One Loop}

The positive semi-definiteness of $M_0$, $M_1$, and $M_2$ in tree-level $N$-scalar theories is an algebraic consequence of single-channel factorization (Figure~\ref{fig:mechanism}(a)). In the general renormalizable $N$-scalar interaction Lagrangian of~\cite{KremmingerTolley2026}, $\Lag_{\mathrm{tree}}^{\mathrm{int}} = -V_{\mathrm{int}}$,
\begin{equation}\label{eq:kt_tree_lag}
\Lag_{\mathrm{tree}}^{\mathrm{int}} = -\frac{1}{2}g_a\phi^2\chi_a - \frac{1}{3!}\lambda_a\phi^3\chi_a - \frac{1}{2}g_{ab}\phi\chi_a\chi_b - \frac{1}{4}\lambda_{ab}\phi^2\chi_a\chi_b - \frac{1}{3!}g_{abc}\chi_a\chi_b\chi_c - V_4(\chi),
\end{equation}
heavy real scalars $\chi_a$ of mass $m_a$ couple to $\phi$ through single-heavy-field portals $g_a$ and $\lambda_a$, alongside multi-heavy-field portals $g_{ab}$, $g_{abc}$, and $\lambda_{ab}$, where $g_a, g_{ab}, g_{abc}$ carry mass dimension $1$ and $\lambda_a, \lambda_{ab}$ are dimensionless. Integrating out $\chi_a$ at tree level absorbs heavy cascade diagrams into the shifted effective $\phi^3\chi_a$ coupling $\widetilde{\lambda}_a \equiv \lambda_a - \sum_b g_{ab}g_b(m_a^2 + 3m_b^2)/m_b^4$. Defining the four real species vectors $u_a \equiv g_a/m_a^3$, $v_a \equiv \widetilde{\lambda}_a/m_a^5$, $w_a \equiv \widetilde{\lambda}_a/m_a^7$, and $x_a \equiv -\sum_b g_{ab}g_b/(m_a^3 m_b^6)$, every entry of $M_0, M_1, M_2$ reduces to a Euclidean inner product $\langle \cdot, \cdot \rangle$ over species $a$:
\begin{equation}\label{eq:gram_origin}
M_0 = \begin{pmatrix} \langle u, u \rangle & \langle u, v \rangle \\ \langle u, v \rangle & \langle v, v \rangle \end{pmatrix},
\qquad
M_1 = \begin{pmatrix} \langle u, u \rangle & \langle u, w \rangle & \langle u, x \rangle \\ \langle u, w \rangle & \langle w, w \rangle & \langle w, x \rangle \\ \langle u, x \rangle & \langle w, x \rangle & \langle x, x \rangle \end{pmatrix},
\qquad
M_2 = \operatorname{Gram}\!\left(u,\, v,\, w + \tfrac{3}{5}x\right).
\end{equation}
Every principal minor is therefore nonnegative by Cauchy--Schwarz, while the sign-indefinite couplings $\lambda_{ab}$ and $g_{abc}$ decouple from $p_D^{(4)}$ and $p_{H,I,J}^{(6)}$. Tree-level scalar positivity is thus a Gram-matrix factorization property.

At one loop, heavy-matter loops do not factorize into a single-channel square (Figure~\ref{fig:mechanism}(b)). Consider a heavy real scalar $\chi$ of mass $M$ coupled to $\phi$ through a cubic portal $-\frac{1}{2}\kappa\phi\chi^2$ and a quartic portal $-\frac{1}{4}\lambda\phi^2\chi^2$, parameterized by $r \equiv \lambda M^2/\kappa^2$. Six external $\phi$ legs attach to the $\chi$ loop in four topologies: hexagons scaling as $\kappa^6$, pentagons as $\kappa^4\lambda$, boxes as $\kappa^2\lambda^2$, and triangles as $\lambda^3$. Each six-point coefficient is therefore a cubic polynomial in $r$:
\begin{equation}\label{eq:r_poly_idea}
\gamma_I(r) = c_{I,0} + c_{I,1} r + c_{I,2} r^2 + c_{I,3} r^3.
\end{equation}
In the pure quartic triangle ($\propto r^3$), every $\phi^2\chi^2$ vertex pairs two external legs into a single momentum sum $p_i + p_j$ entering the loop, so each triangle amplitude is a function of three two-particle invariants $(s_{ij}, s_{kl}, s_{mn})$ alone and can never generate the three-particle polynomial $p_D^{(4)} = \frac{1}{2}\sum s_{ijk}^4$; hence $c_{D,3} = 0$. The remaining terms form a quadratic in $r$ whose pentagon cross-term $c_{D,1}r$ is negative. Whereas four-point $\alpha^{(2)}(r) > 0$ is protected for all real $r$ by the forward $2\to 2$ optical theorem, six-point $\gamma_D^{(4)}(r)$ and $\gamma_J^{(6)}(r)$ lack any positive dispersion integral and dip below zero inside the globally stable window $r \ge \frac{1}{2}$.

A heavy Dirac fermion with scalar Yukawa coupling $M + y\phi$ undergoes an analogous sign flip because its spinor trace mixes mass insertions with loop-momentum numerators of opposite signs. Doubling the heavy sector into a $\Z_2$-symmetric pair ($\phi \to -\phi$, $\chi_+ \leftrightarrow \chi_-$ or $\psi_+ \leftrightarrow \psi_-$) cancels all odd-point vertices while doubling even-point loops. Under Assumption~(A2), the $\Z_2$-doubled scalar at $r = \frac{3}{5}$ breaks $M_0$, $M_1$, and $M_2$ simultaneously, and the $\Z_2$-doubled scalar Yukawa fermion breaks $M_0$ and $M_2$ at eight-derivative order.

\subsection{Why the Linear Six-Point $O(p^8)$ Dual Cone Collapses to Zero}

To rule out every universal linear inequality on six-point $O(p^8)$ couplings, it suffices to exhibit physical models generating both signs of one coordinate while spanning the orthogonal three-dimensional hyperplane in every direction. Globally stable $\Z_2$-symmetric one-loop scalar models realize both $\gamma_D^{(4)} > 0$ at $r = 1$ and $\gamma_D^{(4)} < 0$ at $r = \frac{3}{5}$. Inside the remaining hyperplane $\{\gamma_D^{(4)} = 0\}$, the $\Z_2$-symmetric tree couplings $\lambda_{ab}\phi^2\chi_a\chi_b$ and $g_{abc}\chi_a\chi_b\chi_c$ in~\eqref{eq:kt_tree_lag} drop out of $\gamma_D^{(4)}$ identically and enter $(\gamma_A^{(4)}, \gamma_B^{(4)}, \gamma_C^{(4)})$ linearly with either overall sign. Both signs coexist with global stability of the vacuum at $\phi = \chi_a = 0$ via positive diagonal quartics $\Lambda_\phi\phi^4 + \Lambda_\chi\sum_a\chi_a^4$, while a small-coupling hierarchy keeps tree light-$\phi$ exchange and loop corrections controlled. Whenever four rank-three vectors in a three-dimensional hyperplane obey $\sum_{k=1}^4 c_k w_k = 0$ with $c_k > 0$, their positive cone contains both signs of every direction in that hyperplane; adjoining opposite-sign $\gamma_D^{(4)}$ vectors fills all of $\R^4$ and forces the dual cone of universal linear bounds to $\{0\}$.

\subsection{Why Forward Dispersion Fails Even Under Shift Symmetry}

Imposing continuous shift symmetry ($\phi \to \phi + \text{const}$) removes non-derivative portals and reduces the four-dimensional $O(p^8)$ space to two dimensions, where a single coefficient $c_{\mathrm{shift},2} \equiv \gamma_D^{(4)}$ controls forward $3\to 3$ scattering. To test whether a $3\to 3$ forward dispersion relation proves $c_{\mathrm{shift},2} \ge 0$, we specialize to the collinear-forward configuration $p_1(z) = z\hat p_1$, $p_2 = p_3 = \hat p_2$, $p_4 = -z\hat p_1$, $p_5 = p_6 = -\hat p_2$ with $-2\hat p_1\cdot\hat p_2 = 1$ (defined via a regulated wavepacket limit after subtracting the forward light-$\phi$ pole, Section~\ref{sec:planewave}), giving $s_{12} = z$ and $s_{123} = 2z$. Physically, this is the $O(\varepsilon^4)$ forward scattering amplitude $F(z) = 24\,c_{\mathrm{shift},2}\,z^4 + O(z^6)$ of a probe quantum $\phi(z\hat p_1)$ traversing a classical null plane wave $\phi_{\mathrm{bg}}(x) = 2\varepsilon\cos(\hat p_2\cdot x) = \varepsilon(e^{i\hat p_2\cdot x} + e^{-i\hat p_2\cdot x})$. A background insertion can therefore add momentum $+\hat p_2$ (labeled $2$) or $-\hat p_2$ (labeled $-2$). Denoting by $\A_k$ the transition amplitude from the probe leg $1$ plus $k$ background insertions into a heavy intermediate state $X$, expanding the probe optical theorem $\operatorname{Im}\mathcal{M}_{\mathrm{probe}} = \sum_X |\varepsilon\A_1 + \varepsilon^2\A_2 + \varepsilon^3\A_3 + \dots|^2$ at $O(\varepsilon^4)$ gives
\begin{equation}\label{eq:opt_preview}
\operatorname{Im} F(z) \propto \underbrace{|\A(1,2,2 \to X)|^2}_{\ge 0,\text{ } s_{123}=2z\text{ cut}} + \underbrace{2\operatorname{Re}\!\left[\A(1,2 \to X)^*\,\A(1,2,2,-2 \to X)\right]}_{\text{sign-indefinite } s_{12}=z\text{ interference cut}}.
\end{equation}
The full inclusive probe cross section $\operatorname{Im}\mathcal{M}_{\mathrm{probe}}$ is nonnegative, yet its fixed-$O(\varepsilon^4)$ coefficient mixes a positive three-to-$X$ square at $s_{123} = 2z$ with a sign-indefinite interference cut at $s_{12} = z$ whenever four-point scattering is active. This connected-versus-disconnected optical-theorem subtlety and the accompanying forward light-exchange pole were noted structurally in~\cite{Chandrasekaran2018}. Section~\ref{sec:planewave} supplies a closed-form one-loop realization inside a linear renormalizable $U(1)$ model where the interference term drives $\operatorname{Im}F(z)$ negative across a wide heavy-threshold interval.

\section{One-Loop Failure of Non-Planar PSD Matrices and Triviality of the $O(p^8)$ Dual Cone}
\label{sec:main}

This section establishes our two primary results on general and $\Z_2$-symmetric scalar EFTs under Assumptions~(A1)--(A3): Proposition~\ref{thm:oneloop} shows the simultaneous one-loop breakdown of $M_0$, $M_1$, and $M_2$, and Proposition~\ref{thm:cone} proves the collapse of the linear six-point $O(p^8)$ dual cone.

\subsection{Simultaneous One-Loop Counterexamples to $M_0$, $M_1$, and $M_2$}
\label{sec:oneloop}

To display the simultaneous failure of all three matrices concretely before presenting general formulas, we first exhibit our flagship counterexample in matrix form. In the globally stable, $\Z_2$-doubled heavy-scalar theory~\eqref{eq:flagship_V} at $r = \frac{3}{5}$, working in units of $\frac{1}{16\pi^2}$ with $\kappa = M = 1$, $\Z_2$ symmetry sets all five-point couplings $\beta^{(3)}, \beta_A^{(4)}, \beta_B^{(4)}$ to zero and reduces $M_0$, $M_1$, and $M_2$ in~\eqref{eq:M0_M1}--\eqref{eq:M2} to block-diagonal form:
\begin{align}\label{eq:worked_example}
M_0 &= \begin{pmatrix} +\frac{1}{1000} & 0 \\[3pt] 0 & -\frac{1}{14000} \end{pmatrix},
\qquad
M_1 = \begin{pmatrix}
+\frac{1}{1000} & 0 & 0 \\[3pt]
0 & -\frac{197}{368550000} & -\frac{1433}{360360000} \\[3pt]
0 & -\frac{1433}{360360000} & +\frac{29}{858000}
\end{pmatrix}, \nonumber\\[4pt]
M_2 &= \begin{pmatrix}
+\frac{1}{1000} & 0 & 0 \\[3pt]
0 & -\frac{1}{14000} & +\frac{13}{3780000} \\[3pt]
0 & +\frac{13}{3780000} & +\frac{55633}{8108100000}
\end{pmatrix}.
\end{align}
Negative diagonal entries alone violate positive semi-definiteness in all three matrices: $\gamma_D^{(4)} = -\frac{1}{14000} < 0$ breaks $M_0$ and $M_2$, while $\gamma_J^{(6)} = -\frac{197}{368550000} < 0$ breaks $M_1$, even though four-point positivity $\alpha^{(2)} = +\frac{1}{1000} > 0$ holds. Because $M_0$ and $M_2$ pair entries of distinct coupling orders ($\alpha^{(2)} \sim \kappa^4$ against $\gamma_D^{(4)} \sim \kappa^6$), negative diagonal entries provide coupling-order-independent violations.

To map out the parameter space behind~\eqref{eq:worked_example}, consider the single-species renormalizable heavy-scalar Lagrangian
\begin{equation}\label{eq:scalar_lag}
\Lag_{\mathrm{scalar}} = -\frac{1}{2}(\partial\phi)^2 - \frac{1}{2}(\partial\chi)^2 - \frac{1}{2}M^2\chi^2 - \frac{1}{2}\kappa\phi\chi^2 - \frac{1}{4}\lambda\phi^2\chi^2 - \frac{\lambda_\phi}{4!}\phi^4 - \frac{\lambda_\chi}{4!}\chi^4,
\end{equation}
which is an instance of~\eqref{eq:kt_tree_lag}. Positive self-couplings $\lambda_\phi, \lambda_\chi > 0$ maintain global vacuum stability and UV renormalizability, while radiative-scale $\lambda_\phi$ ensures basis-independent leading one-loop matching under Assumption~(A2). Setting $r \equiv \lambda M^2/\kappa^2$ and $\kappa = M = 1$, this single ratio controls the entire one-loop interference pattern. Proposition~\ref{thm:oneloop} records the parametric scan and our two $\Z_2$-doubled one-loop counterexamples.

\begin{proposition}[Simultaneous one-loop failure of $M_0$, $M_1$, and $M_2$]\label{thm:oneloop}
Under Assumptions~\textup{(A1)--(A3)}, the tree-level scalar PSD inequalities $M_0 \succeq 0$, $M_1 \succeq 0$, and $M_2 \succeq 0$~\eqref{eq:M0_M1}--\eqref{eq:M2} of~\cite{KremmingerTolley2026} do not extend unchanged to leading one-loop matching. Specifically:
\begin{enumerate}
\item[\textup{(a)}] \textbf{Heavy-scalar $r$-family.} Per heavy real scalar species in~\eqref{eq:scalar_lag}, completing the square in $V \supset \frac{1}{2}(M^2 + \kappa\phi + \frac{1}{2}\lambda\phi^2)\chi^2 = \frac{1}{2}[\frac{\lambda}{2}(\phi+\frac{\kappa}{\lambda})^2 + M^2(1 - \frac{1}{2r})]\chi^2$ guarantees a nonnegative heavy mass-squared everywhere in field space for $r \ge \frac{1}{2}$ (and a uniform positive mass gap for $r > \frac{1}{2}$). In units of $\frac{\kappa^n}{16\pi^2 M^{2n+2k-4}}$ at $n$ points and $O(p^{2k})$ ($\kappa = M = 1$), the rational one-loop coefficients entering $M_0, M_1, M_2$ are
\begin{align}\label{eq:scalar_r_exact}
\alpha^{(2)}(r) &= \frac{6r^2 - 8r + 3}{720} > 0 \quad (\forall r \in \R), \qquad
\beta^{(3)}(r) = -\frac{54r^2 - 74r + 25}{15120}, \nonumber\\
\beta_A^{(4)}(r) &= -\frac{r^2}{1575} + \frac{r}{1120} - \frac{1}{3360}, \qquad
\beta_B^{(4)}(r) = -\frac{r^2}{6300} + \frac{r}{3024} - \frac{1}{5040}, \nonumber\\
\gamma_D^{(4)}(r) &= \frac{62r^2 - 74r + 21}{30240}, \qquad
\gamma_H^{(6)}(r) = \frac{1499r^2 - 2846r + 996}{86486400}, \nonumber\\
\gamma_I^{(6)}(r) &= \frac{375r^2 - 1136r + 912}{21621600} > 0 \quad (\forall r \in \R), \nonumber\\
\gamma_J^{(6)}(r) &= \frac{80811r^2 - 100280r + 30816}{972972000}.
\end{align}
Restoring physical dimensions via~\eqref{eq:mass_dims} gives $\alpha^{(2)}(r) = \frac{\kappa^4}{16\pi^2 M^8}\frac{6r^2-8r+3}{720}$, $\gamma_D^{(4)}(r) = \frac{\kappa^6}{16\pi^2 M^{16}}\frac{62r^2-74r+21}{30240}$, and $\gamma_J^{(6)}(r)$ in units $\frac{\kappa^6}{16\pi^2 M^{20}}$. Under $\Z_2$ doubling ($\chi_\pm$ with $\pm\kappa$), even-point coefficients double while odd-point coefficients cancel to zero. In~\eqref{eq:scalar_r_exact}, $\gamma_D^{(4)}(r) < 0$ on $r \in \bigl(\frac{37-\sqrt{67}}{62},\,\frac{37+\sqrt{67}}{62}\bigr) \approx (0.4648,\, 0.7288)$ and $\gamma_J^{(6)}(r) < 0$ on $r \in (0.5602,\, 0.6808)$, with $\det M_1(r) < 0$ on $(0.5485,\, 0.7430)$.

\item[\textup{(b)}] \textbf{Flagship $\Z_2$-doubled scalar counterexample ($r = \frac{3}{5}$).} Consider the $\Z_2$-symmetric ($\phi \to -\phi$, $\chi_+ \leftrightarrow \chi_-$) renormalizable potential
\begin{align}\label{eq:flagship_V}
V(\phi,\chi_+,\chi_-) &= \frac{1}{2}\!\left(M^2 + \kappa\phi + \frac{3\kappa^2}{10M^2}\phi^2\right)\!\chi_+^2 + \frac{1}{2}\!\left(M^2 - \kappa\phi + \frac{3\kappa^2}{10M^2}\phi^2\right)\!\chi_-^2 \nonumber\\
&\quad + \frac{\lambda_\phi}{4!}\phi^4 + \frac{\lambda_\chi}{4!}(\chi_+^4 + \chi_-^4),
\end{align}
with $\lambda_\phi, \lambda_\chi > 0$. Completing the square confirms a global heavy mass gap everywhere in field space:
\begin{equation}\label{eq:mass_sq_min}
M_{\chi_\pm}^2(\phi) = \frac{3\kappa^2}{10M^2}\left(\phi \pm \frac{5M^2}{3\kappa}\right)^2 + \frac{1}{6}M^2 \ge \frac{1}{6}M^2 > 0 \qquad (\forall \phi \in \R).
\end{equation}
Summing $\chi_+$ and $\chi_-$ yields the matrices~\eqref{eq:worked_example}, breaking $M_0$, $M_1$, and $M_2$ simultaneously at leading one-loop order under Assumption~(A2).

\item[\textup{(c)}] \textbf{Dirac fermion with scalar Yukawa coupling ($M_0$ and $M_2$).} For a heavy Dirac fermion with scalar Yukawa interaction $\Lag = \bar\psi\bigl(i\slashed{\partial} - (M + y\phi)\bigr)\psi$---and its $\Z_2$-doubled version $\psi_\pm$ with masses $M \pm y\phi$ and stabilizing quartic $\frac{\lambda_\phi}{4!}\phi^4$---the rational one-loop coefficients per species in units $\frac{y^n}{16\pi^2 M^{n+2k-4}}$ ($y = M = 1$) are
\begin{align}\label{eq:dirac_vals}
\alpha^{(2)} &= +\frac{11}{90}, \qquad
\beta^{(3)} = -\frac{13}{630}, \nonumber\\
\bigl(\gamma_A^{(4)},\gamma_B^{(4)},\gamma_C^{(4)},\gamma_D^{(4)}\bigr) &= \left(-\frac{443}{37800},\; +\frac{289}{3780},\; +\frac{289}{9450},\; -\frac{47}{3780}\right).
\end{align}
Thus $\gamma_D^{(4)} < 0$ and $\det M_0 = -\frac{4633}{2381400} < 0$, violating $M_0 \succeq 0$ and $M_2 \succeq 0$; in the $\Z_2$-doubled model $\beta^{(3)} = 0$ and all even-point entries double. We do not evaluate $O(p^{12})$ or $M_1$ for the Dirac model. By contrast, a pseudoscalar Yukawa coupling $-iy\phi\bar\psi\gamma_5\psi$ gives $\alpha^{(2)} = +\frac{1}{30}$ and $\gamma_D^{(4)} = +\frac{67}{3780} > 0$.
\end{enumerate}
\end{proposition}

Table~\ref{tab:topology} makes the one-loop sign-flip mechanism concrete by decomposing $\gamma_D^{(4)}(r)$ in~\eqref{eq:scalar_r_exact} by loop topology. Around $r = \frac{3}{5}$, the negative $r^1$ pentagon interference term overwhelms the positive $r^0$ hexagon and $r^2$ box contributions, while the pure quartic $r^3$ triangle contributes zero.

\begin{table}[h]
\centering
\footnotesize
\begin{tabular}{@{}lcccc@{}}
\toprule
One-loop six-point topology & Coupling power & Contribution to $\gamma_D^{(4)}(r)$ & Value at $r=\frac{3}{5}$ & Sign \\
\midrule
Hexagon (6 cubic portals) & $\kappa^6 \propto r^0$ & $+\frac{21}{30240}$ & $+\frac{525}{756000}$ & $+$ \\
Pentagon (4 cubic, 1 quartic) & $\kappa^4\lambda \propto r^1$ & $-\frac{74}{30240}\,r$ & $-\frac{1110}{756000}$ & $-$ \\
Box (2 cubic, 2 quartic) & $\kappa^2\lambda^2 \propto r^2$ & $+\frac{62}{30240}\,r^2$ & $+\frac{558}{756000}$ & $+$ \\
Triangle (3 quartic portals) & $\lambda^3 \propto r^3$ & $0$ & $0$ & $0$ \\
\midrule
\textbf{Total (per species)} & & $\frac{62r^2 - 74r + 21}{30240}$ & $-\frac{27}{756000} = -\frac{1}{28000}$ & $\mathbf{-}$ \\
\bottomrule
\end{tabular}
\caption{Topology-by-topology decomposition of $\gamma_D^{(4)}(r)$ in~\eqref{eq:scalar_r_exact} (units $\frac{1}{16\pi^2}$, $\kappa = M = 1$), showing how negative pentagon interference flips the sum negative at $r = \frac{3}{5}$ (doubled to $-\frac{1}{14000}$ in the $\Z_2$-symmetric flagship).}\label{tab:topology}
\end{table}

\begin{proof}[Derivation and verification]
This proof extracts~\eqref{eq:scalar_r_exact}--\eqref{eq:dirac_vals} by rational one-loop integration. The matching is supported by complementary checks whose model and derivative-order coverage is listed in Appendix~\ref{app:matching}.

For a heavy real scalar in~\eqref{eq:scalar_lag}, expanding $\Gamma_{\mathrm{1\text{-}loop}}[\phi] = \frac{i}{2}\operatorname{Tr}\ln(-\Box + M^2 + \kappa\phi + \frac{1}{2}\lambda\phi^2)$ to sixth order in $\phi$ sums all distinct bubble, triangle, box, pentagon, and hexagon topologies with their symmetry factors. Expanding each Feynman-parameter integrand through $O(p^{12})$, integrating over the simplex in rational arithmetic, and projecting onto the four-dimensional bases of Appendix~\ref{app:bases} yields~\eqref{eq:scalar_r_exact}. Evaluating at $r = \frac{3}{5}$ and summing $\chi_+$ and $\chi_-$ gives~\eqref{eq:worked_example}; completing the square gives~\eqref{eq:mass_sq_min}. Evaluating $-i\operatorname{Tr}\ln(i\slashed{\partial} - M - y\phi)$ and $-i\operatorname{Tr}\ln(i\slashed{\partial} - M - iy\phi\gamma_5)$ in rational spinor-trace algebra gives~\eqref{eq:dirac_vals}.

The matching is supported by complementary checks whose model and derivative-order coverage is listed in Appendix~\ref{app:matching}: reproducing the textbook $(\partial\phi)^4$ effective Lagrangians at $r = \frac{1}{2}$ and for scalar Yukawa; verifying the soft-limit mass-shift identity $\A_{n+1}^{(k)}(p_1,\dots,p_n,0) = -(n+2k-4)\A_n^{(k)}$ (in the stated normalized units, where physical amplitudes restore the coupling-to-mass factor) over $\Q$ through $O(p^{12})$ at $r = \frac{1}{2}$ and through $O(p^6)$ in scalar Yukawa Dirac; and matching direct four-dimensional Euclidean momentum-space integration of $\operatorname{Tr}\ln(D_0 + V)$ performed without Feynman parameters and without squaring the $4\times 4$ Dirac operator. Under Assumption~(A2), $\Z_2$ symmetry and radiative-scale $\lambda_\phi$ ensure that these leading one-loop violations are basis-independent and IR-safe.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_scalar_oneloop_violation.pdf}
\caption{\textbf{One-loop heavy-scalar $r$-family and simultaneous failure of $M_0, M_1, M_2$.} \textbf{(a)} Normalized six-point coefficients $\gamma_D^{(4)}(r)/\gamma_D^{(4)}(0)$ (solid navy) and $\gamma_J^{(6)}(r)/\gamma_J^{(6)}(0)$ (dash-dotted crimson) versus $r = \lambda M^2/\kappa^2$. Inside the globally stable region $r \ge \frac{1}{2}$ (shaded green), both coefficients turn negative simultaneously across $r \in (0.560, 0.681)$ (shaded red), highlighted at the stable flagship $r = \frac{3}{5}$ (red stars) and the mass-portal point $r = \frac{1}{2}$ (teal dot). \textbf{(b)} Dual-axis comparison: $\gamma_D^{(4)}(r)/\alpha^{(2)}(r)$ (solid purple, left axis, units $\kappa^2/M^8$) reaches a minimum $\approx -0.0723$ at $r_* \approx 0.613$ (dotted crimson line: scalar Yukawa ratio $-\frac{47}{462}\approx -0.102$ in units $y^2/M^6$), while four-point $\alpha^{(2)}(r)$ (dashed gold, right axis, units $\kappa^4/(16\pi^2 M^8)$) stays positive for all $r \in \R$.}
\label{fig:rfamily}
\end{figure}

Figure~\ref{fig:rfamily} plots~\eqref{eq:scalar_r_exact} across $r \in [0, 1.05]$. Three additional benchmarks complement Proposition~\ref{thm:oneloop} and are separated cleanly from our valid counterexamples in Table~\ref{tab:benchmarks}:
\begin{itemize}
\item \textbf{Mass-portal scalar ($r = \frac{1}{2}$) and pure quartic portal ($\kappa = 0$).} Setting $V = \frac{1}{2}(M+g\phi)^2\chi_+^2 + \frac{1}{2}(M-g\phi)^2\chi_-^2$ gives $r = \frac{1}{2}$ with $\kappa = 2gM$ and $\lambda = 2g^2$. Per species in units $\frac{g^n}{16\pi^2 M^{n+2k-4}}$, we obtain $\alpha^{(2)} = +\frac{1}{90}$ and $\gamma_D^{(4)} = -\frac{1}{945} < 0$, breaking $M_0$ and $M_2$ while preserving $M_1$. By contrast, the pure quartic portal ($\kappa = 0$) contains only triangles and gives $\gamma_D^{(4)} = 0$, sitting on the boundary of the tree-level cone.
\item \textbf{Pure-cubic single scalar ($r = 0$, algebraic diagnostic).} This diagnostic shows that the $3\times 3$ determinant $\det M_2$ can turn negative at one loop even when every diagonal entry and every $2\times 2$ principal minor stays positive. Stabilizing the classical potential $V = \frac{1}{2}M^2\chi^2 + \frac{1}{2}\kappa\phi\chi^2 + \frac{\lambda_\phi}{4!}\phi^4 + \frac{\lambda_\chi}{4!}\chi^4$ around $\phi = \chi = 0$ requires $\lambda_\phi\lambda_\chi \ge \frac{9}{4}\frac{\kappa^4}{M^4}$ (Appendix~\ref{app:certificates}), so radiative-scale $\lambda_\phi$ would force strong coupling $\lambda_\chi \gtrsim 36\pi^2$; hence $r = 0$ sits outside our weakly coupled flagship class. Evaluated perturbatively at one loop, all diagonals and $2\times 2$ minors of $M_2$ are positive, yet $\det M_2 = -\frac{13972537}{5437310022144000000} < 0$ (a relative violation of $-1.464\%$).
\item \textbf{Tree-level massive spin-2 exchange (non-shift-symmetric EFT diagnostic).} A massive vector $3\to 1$ vertex $A_\mu(\partial^\mu\phi)(\partial\phi)^2$ preserves $\gamma_D^{(4)} = +\frac{1}{4} > 0$. By contrast, a massive Fierz--Pauli spin-2 field with kinetic normalization $\Lag_{\mathrm{FP}} = -\frac{1}{2}(\partial h^{\mathrm{TT}})^2 - \frac{1}{2}m^2(h^{\mathrm{TT}})^2$ (propagator $\Pi_{\mu\nu;\rho\sigma}/(m^2 - s_P)$), a $2\to 1$ stress-tensor coupling $g_2 h^{\mu\nu}\partial_\mu\phi\partial_\nu\phi$, and a non-shift-symmetric $3\to 1$ coupling ($m = g_2 = \lambda_2 = 1$) gives $\alpha^{(2)} = +\frac{2}{3}$, $\gamma_D^{(4)} = -\frac{1}{8} < 0$, $\gamma_I^{(6)} = -\frac{35}{24} < 0$, and $\det M_1 = -\frac{1033}{3456} < 0$. (In the shift-symmetric minimally coupled covariant spin-2 diagnostic of Section~\ref{sec:shift} and Appendix~\ref{app:certificates}, expanding $g_{\mu\nu} = \eta_{\mu\nu} + h_{\mu\nu}$ with standard Einstein--Hilbert/Fierz--Pauli kinetic normalization $\Lag_{\mathrm{FP}} = -\frac{1}{4}(\partial h^{\mathrm{TT}})^2 - \frac{1}{4}m^2(h^{\mathrm{TT}})^2$ doubles the propagator to $2\Pi_{\mu\nu;\rho\sigma}/(m^2 - s_P)$ while the canonical metric coupling $+\frac{1}{2}h^{\mu\nu}T_{\mu\nu}$ halves each vertex; together these multiply the four-point exchange by $2\times(\frac{1}{2})^2 = \frac{1}{2}$, scaling $\alpha^{(2)}$ from $+\frac{2}{3}$ to $+\frac{1}{3}$.) Because a single massive spin-2 field is an effective theory below $\Lambda_3$, it serves solely as an auxiliary diagnostic.
\end{itemize}

Table~\ref{tab:benchmarks} gathers all valid renormalizable counterexamples alongside these structural diagnostics. Together, they show that the breakdown of $M_0$, $M_1$, and $M_2$ occurs generically inside standard renormalizable four-dimensional quantum field theories.

\begin{table}[t]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.35}
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}llllll@{}}
\toprule
Model (units $\frac{1}{16\pi^2}$ for 1-loop, $M=1$) & Stability \& gap status & $\alpha^{(2)}$ & $\gamma_D^{(4)}$ & $\gamma_J^{(6)}$ & Matrices broken \\
\midrule
\multicolumn{6}{@{}l}{\textit{Valid renormalizable one-loop completions (radiative-scale $\lambda_\phi$)}} \\
$\Z_2$-doubled heavy scalar ($r = \frac{3}{5}$) & Global pot., global heavy gap & $+\frac{1}{1000}$ & $-\frac{1}{14000}$ & $-\frac{197}{368550000}$ & $M_0, M_1, M_2$ \\
$\Z_2$-doubled mass-portal ($r = \frac{1}{2}$, $g=1$) & Global pot., gap at $\phi = 0$ & $+\frac{1}{45}$ & $-\frac{2}{945}$ & $> 0$ & $M_0, M_2$ \\
Scalar Yukawa Dirac ($\Z_2$-doubled, $y=1$) & Global $\lambda_\phi\phi^4$, local gap $M$ & $+\frac{11}{45}$ & $-\frac{47}{1890}$ & --- & $M_0, M_2$ \\
Pseudoscalar Yukawa Dirac ($y=1$) & Global $\lambda_\phi\phi^4$, global gap & $+\frac{1}{30}$ & $+\frac{67}{3780}$ & --- & None at $O(p^8)$ \\
Pure quartic portal ($\kappa = 0$) & Global pot., global heavy gap & $> 0$ & $0$ & $0$ & Boundary \\
\midrule
\multicolumn{6}{@{}l}{\textit{Auxiliary structural diagnostics (not claimed as valid counterexamples)}} \\
Single pure-cubic scalar ($r = 0$) & 1-loop diag.\ ($\lambda_\phi\lambda_\chi \ge \frac{9}{4}\kappa^4/M^4$) & $+\frac{1}{240}$ & $+\frac{1}{1440}$ & $+\frac{428}{13513500}$ & $M_2$ ($\det M_2 < 0$) \\
Massive spin-2 Fierz--Pauli ($3\to 1$) & EFT tree diag.\ (cutoff $\Lambda_3$) & $+\frac{2}{3}$ & $-\frac{1}{8}$ & $> 0$ & $M_0, M_1, M_2$ \\
\bottomrule
\end{tabular}
\caption{Rational low-energy Wilson coefficients and PSD matrix violations, separating valid renormalizable one-loop completions at radiative-scale $\lambda_\phi$ (top) from auxiliary diagnostics (bottom).}\label{tab:benchmarks}
\end{table}

\subsection{Triviality of the Linear Six-Point $O(p^8)$ Dual Cone}
\label{sec:cone}

After Proposition~\ref{thm:oneloop}, the natural next question is whether some other linear combination of the four six-point $O(p^8)$ Wilson coefficients $\vec{\gamma}^{(4)} \equiv (\gamma_A^{(4)}, \gamma_B^{(4)}, \gamma_C^{(4)}, \gamma_D^{(4)}) \in \R^4$ remains universally nonnegative. Proposition~\ref{thm:cone} answers this in the negative using six weakly coupled, globally vacuum-stable $\Z_2$-symmetric scalar theories.

\begin{proposition}[Triviality of the linear six-point $O(p^8)$ dual cone]\label{thm:cone}
Let $\Cuv|_{6\mathrm{pt}, O(p^8)} \subset \R^4$ denote the convex cone generated by the six-point eight-derivative contact vectors $\vec{\gamma}^{(4)}$ of weakly coupled, globally vacuum-stable, renormalizable four-dimensional scalar theories---either general or restricted to $\Z_2$ symmetry ($\phi \to -\phi$)---in the controlled perturbative matching regime of Assumptions~\textup{(A1)--(A3)}. Then
\begin{equation}\label{eq:cone_trivial}
\Cuv\big|_{6\mathrm{pt},\,O(p^8)} = \R^4
\qquad \Longrightarrow \qquad
\Cuv^*\big|_{6\mathrm{pt},\,O(p^8)} \equiv \bigl\{v \in \R^4 : v\cdot \vec{\gamma}^{(4)} \ge 0\ \forall\,\vec{\gamma}^{(4)} \in \Cuv\bigr\} = \{0\}.
\end{equation}
Hence no nonzero universal linear inequality $v\cdot\vec{\gamma}^{(4)} \ge 0$ holds on these four six-point $O(p^8)$ coordinates alone in this perturbative matching class.
\end{proposition}

\begin{proof}
This proof separates a rational algebraic identity for six leading-order pure-scalar vectors in Steps~1--2 from a controlled small-coupling persistence argument in Step~3 that incorporates tree-level light-$\phi$ exchange shifts and conditional higher-loop robustness bounds.

\emph{Step 1: Idealized tree-level spanning set inside $\{\gamma_D^{(4)} = 0\}$.} In the $\Z_2$-symmetric multi-scalar Lagrangian~\eqref{eq:kt_tree_lag} with $\lambda_a = g_{ab} = 0$, tree diagrams linear in the cross-quartic $\lambda_{ab}\phi^2\chi_a\chi_b$ and heavy cubic $g_{abc}\chi_a\chi_b\chi_c$ satisfy $\gamma_D^{(4)} = 0$ identically (Appendix~\ref{app:certificates}). Normalizing to $M = g_a = 1$, we evaluate the $\lambda_{ab}$ exchange at two mass pairs---$\lambda_{12} = -1$ with $(m_1^2, m_2^2) = (1,1)$ and $\lambda_{12} = +1$ with $(1,2)$---and the three-species $g_{123}$ star diagram at two mass triples---$g_{123} = -1$ with $(1,1,1)$ and $g_{123} = +1$ with $(1,2,3)$. This yields four rational vectors:
\begin{align}\label{eq:four_gens}
w_1 &= \bigl(14,\, 2,\, 0,\, 0\bigr), &
w_2 &= \bigl(-\tfrac{7}{2},\, -\tfrac{1}{4},\, 0,\, 0\bigr), \nonumber\\
w_3 &= \bigl(-27,\, -12,\, 3,\, 0\bigr), &
w_4 &= \bigl(\tfrac{1687}{1296},\, \tfrac{25}{108},\, -\tfrac{11}{216},\, 0\bigr).
\end{align}
Direct rational arithmetic shows that $\{w_1, w_2, w_3\}$ has rank $3$ inside $\{\gamma_D^{(4)} = 0\}$ and that the four vectors obey the positive linear relation
\begin{equation}\label{eq:pos_relation}
\frac{589}{18144}\,w_1 + \frac{841}{2268}\,w_2 + \frac{11}{648}\,w_3 + w_4 = (0, 0, 0, 0).
\end{equation}
Thus the positive cone of $\{w_1, w_2, w_3, w_4\}$ fills the entire hyperplane $\{\gamma_D^{(4)} = 0\}$.

\emph{Step 2: Six-vector pure-scalar leading-order relation in $\R^4$.} Opposite-sign $\gamma_D^{(4)}$ directions come from the globally stable $\Z_2$-doubled one-loop scalar family~\eqref{eq:scalar_r_exact} at $r = 1$ (where $M_{\chi_\pm}^2(\phi) \ge \frac{1}{2}M^2$) and $r = \frac{3}{5}$ (where $M_{\chi_\pm}^2(\phi) \ge \frac{1}{6}M^2$). In normalized leading-order units ($\frac{\kappa^6}{16\pi^2 M^{16}} = 1$, absorbing positive overall factors into cone weights), the two vectors are
\begin{align}\label{eq:vpm_exact}
v_+^{\mathrm{sc}} &= \left(+\frac{47}{151200},\; +\frac{1}{15120},\; +\frac{1}{151200},\; +\frac{1}{1680}\right), \nonumber\\
v_-^{\mathrm{sc}} &= \left(-\frac{727}{6300000},\; +\frac{167}{630000},\; +\frac{499}{6300000},\; -\frac{1}{14000}\right).
\end{align}
The set $\{w_1, w_2, w_3, v_+^{\mathrm{sc}}\}$ is a basis of $\R^4$ with $\det(w_1, w_2, w_3, v_+^{\mathrm{sc}}) = \frac{1}{160} \neq 0$, and the six leading vectors obey the positive linear dependence
\begin{equation}\label{eq:six_pos}
\frac{88597}{3175200}\,w_1 + \frac{702713}{1984500}\,w_2 + \frac{1357}{81000}\,w_3 + w_4 + v_+^{\mathrm{sc}} + \frac{25}{3}\,v_-^{\mathrm{sc}} = (0, 0, 0, 0).
\end{equation}
An alternative positive-$D$ certificate using the pseudoscalar Yukawa fermion appears in Appendix~\ref{app:certificates};~\eqref{eq:six_pos} keeps all six models inside the same scalar Lagrangian class.

\emph{Step 3: Weakly coupled realization, global stability, and perturbation control.} To realize~\eqref{eq:six_pos} inside six concrete globally vacuum-stable $\Z_2$-symmetric scalar theories, introduce a small positive coupling parameter $\eta > 0$ and fix $c_\phi = 20$ and $c_\chi = 10$:
\begin{itemize}
\item For the two $\lambda_{ab}$ models ($w_1, w_2$, with symmetric $\lambda_{12} = \lambda_{21}$ and $g_{abc} = 0$), set $g_a = \eta M$, $|\lambda_{12}| = \eta^{3/2}$, $\Lambda_\phi = c_\phi \eta^2$, and $\Lambda_\chi = c_\chi \eta$.
\item For the two three-species $g_{123}$ star models ($w_3, w_4$, with $\lambda_{ab} = 0$), set $g_a = \eta M$, $|g_{123}| = \eta^{1/2} M$, $\Lambda_\phi = c_\phi \eta^2$, and $\Lambda_\chi = c_\chi \eta$.
\item For the two $\Z_2$-doubled one-loop models ($v_+^{\mathrm{sc}}$ at $r = 1$ and $v_-^{\mathrm{sc}}$ at $r = \frac{3}{5}$), set $\kappa = \eta M$, $\lambda = r\eta^2$, radiative-scale $\lambda_\phi \sim \frac{\eta^4}{16\pi^2}$, and $\lambda_\chi = \eta^2$.
\end{itemize}
Sum-of-squares decompositions of the classical potentials (Appendix~\ref{app:certificates}) prove $V(\phi, \chi_a) > 0$ for all $(\phi, \chi_a) \neq (0,0)$ and every $\eta > 0$: for $w_1, w_2$ this holds whenever $\Lambda_\phi > 6\sum_a g_a^2/m_a^2 + 18\lambda_{12}^2/\Lambda_\chi$, and for $w_3, w_4$ whenever $\Lambda_\phi > 6\sum_a g_a^2/m_a^2$ and $\Lambda_\chi \ge \frac{8}{3}g_{123}^2/\min_a m_a^2$. Both inequalities hold with margin at $c_\phi = 20, c_\chi = 10$ for all four mass choices.

In each tree model ($k = 1, \dots, 4$), the leading linear-in-$(\lambda_{12}, g_{123})$ amplitude scales as $\eta^{7/2}/M^{10}$, while subleading tree and loop effects separate cleanly:
\begin{enumerate}
\item \emph{Tree-level light-$\phi$ exchange shifts.} Fixing the canonical symmetric on-shell four-point EFT basis in the elementary symmetric invariants $e_2 = s_{12}s_{13}+s_{12}s_{23}+s_{13}s_{23}$ and $e_3 = s_{12}s_{13}s_{23}$ (with no redundant $e_1 = s_{123} = -p_{\mathrm{int}}^2$ terms), the tree-level UV-minus-EFT light-$\phi$ exchange yields rational $O(\eta^4)$ shifts $\eta^{1/2}\Delta w_k$ listed in Appendix~\ref{app:certificates}. The tree-corrected normalized vectors are therefore $\widetilde{w}_k^{\mathrm{tree}}(\eta) = w_k + \eta^{1/2}\Delta w_k$.
\item \emph{Higher-loop scaling and conditional robustness margin.} Heavy one-loop corrections in $w_{1,\dots,4}$ (including $\lambda_{12}^3$ and $g_a^3 g_{123}^3$ triangles, radiatively induced $\delta\lambda_{ab}$, and $\Lambda_\chi$-dressed loops) scale by loop power counting as $O(\frac{\eta}{16\pi^2})$ relative to $\eta^{7/2}$, while light-$\phi$ $\Lambda_\phi^3$ loops scale as $O(\frac{\eta^{5/2}}{16\pi^2})$. In the two one-loop models, Assumption~(A2) places two-loop and off-shell corrections at relative order $O(\frac{\eta^2}{16\pi^2})$.
\end{enumerate}

Evaluating the determinant and Cramer's-rule weights of $[\widetilde{w}_1^{\mathrm{tree}}(\eta), \widetilde{w}_2^{\mathrm{tree}}(\eta), \widetilde{w}_3^{\mathrm{tree}}(\eta), v_-^{\mathrm{sc}}]$ over $\Q$ proves algebraically that across the interval $0 < \eta \le 10^{-8}$, the matrix stays invertible and all six tree-corrected weights remain positive (explicit rational shifts, interval bounds, and the benchmark $\eta = 10^{-8}$ relation appear in Appendix~\ref{app:certificates}). A finite-matrix Banach--Neumann bound (Appendix~\ref{app:certificates}) further provides a conditional robustness margin around $\eta = 10^{-8}$: any residual higher-loop perturbations smaller than the Appendix~\ref{app:certificates} norm thresholds preserve both linear independence and positivity of all six weights. We distinguish the algebraic and perturbative parts of this argument clearly: the leading-order spanning identity and the tree-level light-$\phi$ interval verification are rational algebraic theorems, while extending them to higher loops relies on standard loop power counting at sufficiently small coupling rather than an all-orders QFT loop remainder theorem. Taking the dot product of any $v \in \Cuv^*$ with the resulting positive relation forces $v = 0$, yielding $\Cuv|_{6\mathrm{pt}, O(p^8)} = \R^4$ and $\Cuv^*|_{6\mathrm{pt}, O(p^8)} = \{0\}$ in both the general and $\Z_2$-symmetric perturbative matching classes.
\end{proof}

Proposition~\ref{thm:cone} rules out universal linear six-point-only $O(p^8)$ bounds in this matching class, while leaving open nonlinear mixed-multiplicity bounds relating $\gamma_D^{(4)}$ of mass dimension $-10$ to four-point $\alpha^{(2)}$ of dimension $-4$ and the mass gap $M$. Dimensionally consistent candidates include $\gamma_D^{(4)} \ge -C\,\alpha^{(2)}/M^6$ and $\gamma_D^{(4)} \ge -C'(\alpha^{(2)})^{3/2}/M^4$. As shown in Figure~\ref{fig:rfamily}(b), across the heavy-scalar $r$-family~\eqref{eq:scalar_r_exact}, the ratio $\gamma_D^{(4)}(r)/\alpha^{(2)}(r)$ stays bounded below by
\begin{equation}\label{eq:ratio_min}
\min_{r \in \R}\frac{\gamma_D^{(4)}(r)}{\alpha^{(2)}(r)} = \left(\frac{2}{21} - \frac{\sqrt{22}}{28}\right)\frac{\kappa^2}{M^8} \approx -0.0723\,\frac{\kappa^2}{M^8}
\qquad \text{at } r_* = \frac{15}{13} - \frac{3\sqrt{22}}{26} \approx 0.6126,
\end{equation}
and for a single species $\min_r \gamma_D^{(4)}/(\alpha^{(2)})^{3/2} \approx -3.283\cdot\frac{4\pi}{M^4}$ at $r \approx 0.6181$. Scalar Yukawa Dirac fermions give $\gamma_D^{(4)}/\alpha^{(2)} = -\frac{47}{462}\frac{y^2}{M^6} \approx -0.1017\,\frac{y^2}{M^6}$. Whether a universal nonlinear mixed-multiplicity lower bound holds across general multi-species completions remains an open problem.

\section{Shift-Symmetric Subspace and the Forward Dispersive Obstruction}
\label{sec:shift}

Having eliminated universal linear six-point $O(p^8)$ bounds in general and $\Z_2$-symmetric scalar theories, we now test whether continuous shift symmetry ($\phi \to \phi + \text{const}$) restores positivity---and show why naive $3\to 3$ forward dispersion fails even when shift symmetry is imposed.

\subsection{The Two-Dimensional Adler-Zero Subspace and Linear Completions}
\label{sec:shift_benchmarks}

Continuous shift symmetry requires every six-point contact amplitude to obey the single-soft Adler zero $\A_{6\phi}(p_6 \to 0) = 0$. Setting $p_6 = 0$ in~\eqref{eq:p4_explicit} sends $s_{i6} \to 0$ and $s_{ij6} \to s_{ij}$, projecting the four six-point $O(p^8)$ polynomials onto the two five-point polynomials $\{q_A^{(4)}, q_B^{(4)}\}$ via $p_A^{(4)} \to q_A^{(4)}$, $p_B^{(4)} \to q_B^{(4)}$, $p_C^{(4)} \to q_A^{(4)} + 2q_B^{(4)}$, and $p_D^{(4)} \to q_A^{(4)}$. Requiring both coefficients to vanish imposes $\gamma_A^{(4)} + \gamma_C^{(4)} + \gamma_D^{(4)} = 0$ and $\gamma_B^{(4)} + 2\gamma_C^{(4)} = 0$, leaving a two-dimensional nullspace spanned by
\begin{equation}\label{eq:shift_basis}
Q_1^{\mathrm{shift}} \equiv -p_A^{(4)} - 2p_B^{(4)} + p_C^{(4)},
\qquad
Q_2^{\mathrm{shift}} \equiv -p_A^{(4)} + p_D^{(4)}.
\end{equation}
Every shift-symmetric six-point $O(p^8)$ contact amplitude therefore expands as $\A_{6\phi}^{(4)} = c_{\mathrm{shift},1} Q_1^{\mathrm{shift}} + c_{\mathrm{shift},2} Q_2^{\mathrm{shift}}$, where $c_{\mathrm{shift},1} = \gamma_C^{(4)}$ and $c_{\mathrm{shift},2} = \gamma_D^{(4)}$. At $O(p^{10})$ and $O(p^{12})$, the shift-symmetric dimensions are $3$ and $8$.

The geometric role of the basis~\eqref{eq:shift_basis} becomes clear on the $3\to 3$ forward scattering slice ($p_4 = -p_1$, $p_5 = -p_2$, $p_6 = -p_3$), parameterized by $a \equiv s_{12}$, $b \equiv s_{13}$, and $c \equiv s_{23}$. Writing $\Sigma_4 \equiv a^4 + b^4 + c^4$ and $\Sigma_{22} \equiv a^2b^2 + b^2c^2 + c^2a^2$, direct substitution into~\eqref{eq:p4_explicit} gives $p_A^{(4)} = 4\Sigma_4$, $p_B^{(4)} = 2\Sigma_4 + 8\Sigma_{22}$, $p_C^{(4)} = 8\Sigma_4 + 16\Sigma_{22}$, and $p_D^{(4)} = 4\Sigma_4 + 24\Sigma_{22}$, whence
\begin{equation}\label{eq:forward_3to3}
Q_1^{\mathrm{shift}}\big|_{3\to 3\text{ fwd}} \equiv 0,
\qquad
Q_2^{\mathrm{shift}}\big|_{3\to 3\text{ fwd}} = 24\bigl(a^2 b^2 + b^2 c^2 + c^2 a^2\bigr) > 0.
\end{equation}
Because $Q_1^{\mathrm{shift}}$ vanishes identically across the $3\to 3$ forward slice, $c_{\mathrm{shift},2} \equiv \gamma_D^{(4)}$ is the sole forward eight-derivative coupling and the natural candidate for a shift-symmetric positivity bound.

\begin{table}[t]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.35}
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Shift-Symmetric Model & Type & $\alpha^{(2)}$ (see caption) & $c_{\mathrm{shift},1}$ & $c_{\mathrm{shift},2} \equiv \gamma_D^{(4)}$ \\
\midrule
\multicolumn{5}{@{}l}{\textit{Linear renormalizable tree-level and one-loop shift-symmetric completions}} \\
$O(2)$ linear sigma model (radial $\rho$) & Renorm.\ tree & $+\frac{1}{f^2 m_\rho^2}$ & $-\frac{1}{2f^4 m_\rho^6}$ & $0$ \\
Two-Higgs Abelian--Higgs ($\rho\text{-}Z\text{-}\rho$ chain) & Renorm.\ tree & $>0$ & $-\frac{1}{m_\rho^6 m_Z^2}-\frac{1}{2m_\rho^4 m_Z^4}$ & $+\frac{1}{4m_\rho^4 m_Z^4} > 0$ \\
Linear $U(1)$ Axion--Dirac ($M \ll m_\rho \ll f$) & Renorm.\ 1-loop & $\alpha_\psi^{(2)} = +\frac{1}{6}$ & $-\frac{1}{420}$ & $+\frac{1}{840} > 0$ \\
Linear $U(1)$ Split-Mass Scalar (small $\delta$) & Renorm.\ 1-loop & $\alpha_\chi^{(2)} = \frac{\delta^2}{60} - \frac{\delta^4}{168}$ & $+\frac{\delta^4}{1512}$ & $+\frac{\delta^2}{2520} - \frac{2\delta^4}{10395} > 0$ \\
\midrule
\multicolumn{5}{@{}l}{\textit{Nonlinear EFT heavy-matter and spinning diagnostics (not linear renormalizable completions)}} \\
Nonlinear Split-Mass Scalar ($M_2 \ll M_1$) & EFT 1-loop & $\alpha_\chi^{(2)} > 0$ & $-\frac{1}{24}$ & $+\frac{1}{48} > 0$ \\
Derivative portal $(\partial\phi)^2\chi^2$ (dim-6 EFT) & EFT 1-loop & $> 0$ & $-\frac{1}{2}$ & $0$ \\
Massive Proca $3\to 1$ ($A_\mu\partial^\mu\phi(\partial\phi)^2$) & EFT tree & $0$ & $-\frac{1}{2}$ & $+\frac{1}{4} > 0$ \\
Covariant massive spin-2 (EFT-matched) & EFT tree ($\Lambda_3$) & $+\frac{1}{3}$ & $-\frac{7}{36}$ & $-\frac{1}{18} < 0$ \\
\bottomrule
\end{tabular}
\caption{Rational $O(p^8)$ coordinates $(c_{\mathrm{shift},1}, c_{\mathrm{shift},2})$ across shift-symmetric models, separating linear renormalizable UV completions (top) from nonlinear EFT and spinning diagnostics (bottom). In the linear $U(1)$ one-loop rows ($M \ll m_\rho \ll f$), we list the heavy-matter loop contributions $\alpha_{\psi,\chi}^{(2)}$ (in units $\frac{1}{16\pi^2 f^4}$) and $(c_{\mathrm{shift},1,\chi}, c_{\mathrm{shift},2,\chi})$ (in units $\frac{1}{16\pi^2 f^6 M^4}$, through $O(\delta^4)$ in the bare parameter $\delta = \Delta^2/M^2$ after propagating $\overline{M}^2 = M^2(1+\delta^2/2)$). Note that the full four-point coupling $\alpha_{\mathrm{total}}^{(2)} = \frac{1}{f^2 m_\rho^2} + \alpha_{\psi,\chi}^{(2)}$ is dominated by tree radial exchange for $m_\rho \ll f$, even though radial six-point terms are suppressed. The nonlinear $M_2 \ll M_1$ row is in units $\frac{1}{16\pi^2 f^6 M_1^2 M_2^2}$; two-Higgs sets $g_1=g_2=1$; spinning EFT trees set $m=1$.}\label{tab:shift}
\end{table}

To test shift-symmetric completions within renormalizable QFT, every nonlinear Goldstone-matter interaction must be embedded in a linear completion containing a heavy radial mode $\rho$. Without a radial mode, interactions such as $\bar\psi(i\slashed{\partial} - M e^{i\gamma_5\phi/f})\psi$ or $-\frac{\Delta^2}{2}(e^{i\phi/f}\chi^2 + \mathrm{h.c.})$ are non-renormalizable EFTs. Below we construct globally vacuum-stable, weakly coupled linear renormalizable $U(1)$ completions for our one-loop benchmarks and summarize all models in Table~\ref{tab:shift}:
\begin{itemize}
\item \emph{Tree-level linear Goldstone completions.} In the $O(2)$ linear sigma model $\Lag = -|\partial\Phi|^2 - \frac{\lambda_\Phi}{4}(2|\Phi|^2 - f^2)^2$ with $\Phi = \frac{1}{\sqrt{2}}(f+\rho)e^{i\phi/f}$ and $m_\rho^2 = 2\lambda_\Phi f^2$, integrating out $\rho$ yields $\alpha^{(2)} = \frac{1}{f^2 m_\rho^2}$ and $(c_{\mathrm{shift},1}, c_{\mathrm{shift},2}) = (-\frac{1}{2f^4 m_\rho^6}, 0)$, verified in both polar and Cartesian coordinates through $O(p^8)$. In a renormalizable two-Higgs Abelian--Higgs model ($U(1)_{\mathrm{gauge}}\times U(1)_{\mathrm{global}}$ with two complex scalars of distinct gauge charges), one phase is eaten by the massive gauge boson $Z_\mu$ while the orthogonal Goldstone $\phi$ couples via $g_1\rho(\partial\phi)^2 + g_2 Z^\mu\rho\partial_\mu\phi$, generating a tree-level $\rho\text{-}Z\text{-}\rho$ chain with $c_{\mathrm{shift},2} = +\frac{g_1^2 g_2^2}{4m_\rho^4 m_Z^4} > 0$.

\item \emph{Linear renormalizable $U(1)$ Axion--Dirac completion.} Consider the renormalizable Yukawa-coupled $U(1)$ linear sigma model
\begin{equation}\label{eq:lin_axion_dirac}
\Lag_{\mathrm{PQ}} = -|\partial\Phi|^2 - \frac{\lambda_\Phi}{4}\bigl(2|\Phi|^2 - f^2\bigr)^2 + \bar\psi\, i\slashed{\partial}\psi - y_f\bigl(\Phi\,\bar\psi_L\psi_R + \Phi^*\,\bar\psi_R\psi_L\bigr),
\end{equation}
invariant under $\Phi \to e^{i\alpha}\Phi$, $\psi \to e^{-i\alpha\gamma_5/2}\psi$. Expanding around $|\Phi| = f/\sqrt{2}$ yields a massless Goldstone $\phi$, a heavy Dirac fermion of mass $M = y_f f/\sqrt{2}$ coupled via $-M(1+\rho/f)\bar\psi e^{i\gamma_5\phi/f}\psi$, and a radial scalar of mass $m_\rho = \sqrt{2\lambda_\Phi}\,f$. In the hierarchy $y_f \ll \lambda_\Phi^{3/4}/(4\pi)^{1/2} \ll 1$, where $M \ll m_\rho \ll f$, the heavy-fermion one-loop contribution at $O(p^8)$ scales as $\frac{1}{16\pi^2 f^6 M^4}$ and gives $c_{\mathrm{shift},1} = -\frac{1}{420}$ and $c_{\mathrm{shift},2} = +\frac{1}{840}$. Appendix~\ref{app:matching} cross-checks this matching in $d = 4 - 2\epsilon$ against the chirally rotated derivative basis. At six points, all radial contributions are suppressed: tree-level $\rho$ exchange scales as $\frac{1}{f^4 m_\rho^6}$ (ratio $\frac{2\pi^2 y_f^4}{\lambda_\Phi^3} \ll 1$, and zero in $c_{\mathrm{shift},2}$), virtual-$\rho$ dressings scale as $O(M^2/m_\rho^2)$, and $\rho$-loops scale as $O(M^4/m_\rho^4)$. At four points, however, tree radial exchange $\frac{1}{f^2 m_\rho^2}$ still dominates the fermion loop piece $\alpha_\psi^{(2)} \sim \frac{1}{16\pi^2 f^4}$ because $m_\rho \ll f$; Table~\ref{tab:shift} labels $\alpha_\psi^{(2)}$ separately to avoid conflating the two.

\item \emph{Linear renormalizable $U(1)$ Split-Mass Complex Scalar completion.} Consider the renormalizable two-scalar theory
\begin{align}\label{eq:lin_split_mass}
\Lag_{\mathrm{split\text{-}lin}} &= -|\partial\Phi|^2 - \frac{\lambda_\Phi}{4}\bigl(2|\Phi|^2 - f^2\bigr)^2 - |\partial\chi|^2 - M^2|\chi|^2 \nonumber\\
&\quad - \frac{\mu_\chi}{\sqrt{2}}\bigl(\Phi\chi^2 + \Phi^*\chi^{*2}\bigr) - \lambda_{\Phi\chi}|\Phi|^2|\chi|^2 - \lambda_\chi|\chi|^4,
\end{align}
invariant under $\Phi \to e^{i\alpha}\Phi$, $\chi \to e^{-i\alpha/2}\chi$. Setting $\Delta^2 \equiv \mu_\chi f$, $\delta \equiv \Delta^2/M^2 \in (0,1)$, and $\lambda_{\Phi\chi} = \mu_\chi^2/M^2 = \delta^2 M^2/f^2$ (with $\lambda_\Phi, \lambda_\chi > 0$), completing the square in $|\Phi|$ gives $M^2 - \sqrt{2}\mu_\chi|\Phi| + \lambda_{\Phi\chi}|\Phi|^2 = \lambda_{\Phi\chi}(|\Phi| - \frac{\mu_\chi}{\sqrt{2}\lambda_{\Phi\chi}})^2 + \frac{1}{2}M^2 \ge \frac{1}{2}M^2$ for all $|\Phi| \ge 0$, guaranteeing global vacuum stability at $|\Phi| = f/\sqrt{2}, \chi = 0$ with radial mass $m_\rho = \sqrt{2\lambda_\Phi}\,f$.

At the vacuum $|\Phi| = f/\sqrt{2}$, the portal $\lambda_{\Phi\chi}|\Phi|^2|\chi|^2$ shifts the physical mean heavy mass-squared to
\begin{equation}\label{eq:split_mbar}
M_{1,2}^2 = M^2\!\left(1 + \frac{\delta^2}{2} \pm \delta\right),
\qquad
\overline{M}^2 \equiv M^2\!\left(1 + \frac{\delta^2}{2}\right),
\qquad
\overline{\delta} \equiv \frac{\delta}{1 + \delta^2/2}.
\end{equation}
This vacuum mass shift is $O(\delta^2)$ and is \emph{not} suppressed by $M^2/m_\rho^2$. Propagating $(\overline{M}^2, \overline{\delta})$ through the heavy-matter one-loop expressions $\alpha_\chi^{(2)} = \frac{1}{16\pi^2 f^4}(\frac{\overline{\delta}^2}{60} + \frac{3\overline{\delta}^4}{280} + \dots)$ and $c_{\mathrm{shift},2,\chi} = \frac{1}{16\pi^2 f^6 \overline{M}^4}(\frac{\overline{\delta}^2}{2520} + \frac{5\overline{\delta}^4}{8316} + \dots)$ updates their expansions in the bare parameters $(M,\delta)$ to
\begin{align}\label{eq:split_propagated}
\alpha_\chi^{(2)} &= \frac{1}{16\pi^2 f^4}\left(\frac{\delta^2}{60} - \frac{\delta^4}{168} + O(\delta^6)\right), \nonumber\\
c_{\mathrm{shift},1,\chi} &= \frac{1}{16\pi^2 f^6 M^4}\left(\frac{\delta^4}{1512} + O(\delta^6)\right), \nonumber\\
c_{\mathrm{shift},2,\chi} &= \frac{1}{16\pi^2 f^6 M^4}\left(\frac{\delta^2}{2520} - \frac{2\delta^4}{10395} + O(\delta^6)\right),
\end{align}
leaving the leading $O(\delta^4)$ coefficient of $c_{\mathrm{shift},1,\chi}$ and the leading $O(\delta^2)$ absorptive mechanism of Proposition~\ref{thm:planewave} unchanged. In the hierarchy $M \ll m_\rho \ll f$ with $\lambda_\Phi, \lambda_\chi, \delta \ll 1$ and $\frac{2\pi^2}{\delta^4\lambda_\Phi^3}(M/f)^4 \ll 1$, all extra six-point radial effects are suppressed relative to~\eqref{eq:split_propagated}: tree $\rho$ exchange scales as $\frac{1}{f^4 m_\rho^6}$ and vanishes in $c_{\mathrm{shift},2}$, virtual-$\rho$ dressings enter at $O(M^2/m_\rho^2)$, and light-$\phi$ loops enter at $O(M^6/(\delta^2 m_\rho^6))$. Moreover, $M^2$ is radiatively stable against $\rho$ loops because $\frac{\lambda_{\Phi\chi}m_\rho^2}{16\pi^2} = \frac{\delta^2\lambda_\Phi}{8\pi^2}M^2 \ll M^2$. As in the Axion--Dirac model, the full four-point coupling $\alpha_{\mathrm{total}}^{(2)} = \frac{1}{f^2 m_\rho^2} + \alpha_\chi^{(2)}$ is dominated by tree radial exchange when $m_\rho \ll f$. Furthermore, because~\eqref{eq:split_mbar} satisfies $M_{\mathrm{light}}^2/M_{\mathrm{heavy}}^2 = \frac{1+\delta^2/2-\delta}{1+\delta^2/2+\delta} \ge \frac{1}{5}$ for all $0 < \delta < 1$, this linear completion does not realize the hierarchical limit $M_2 \ll M_1$, which is therefore placed in the nonlinear EFT block of Table~\ref{tab:shift}.

\item \emph{Nonlinear EFT and spinning diagnostics.} The lower block of Table~\ref{tab:shift} collects non-renormalizable benchmarks: the nonlinear $M_2 \ll M_1$ split-mass limit, the dimension-6 derivative portal $(\partial\phi)^2\chi^2$, massive Proca $3\to 1$ exchange, and minimally coupled covariant massive spin-2 exchange below its cutoff $\Lambda_3$ (Appendix~\ref{app:certificates}).
\end{itemize}

Three patterns stand out in Table~\ref{tab:shift}. First, $c_{\mathrm{shift},1}$ has indefinite sign across linear renormalizable shift-symmetric completions ($-\frac{1}{420}$ in Axion--Dirac and $-\frac{1}{2f^4 m_\rho^6}$ in the $O(2)$ linear sigma model versus $+\frac{\delta^4}{1512}$ in the Split-Mass Complex Scalar). Second, every tested linear renormalizable shift-symmetric completion satisfies $c_{\mathrm{shift},2} \ge 0$. Third, covariant massive spin-2 exchange yields $c_{\mathrm{shift},2} = -\frac{1}{18} < 0$ (combining $-\frac{1}{12}$ from the covariant $h^2(\partial\phi)^2$ chain with $+\frac{1}{36}$ from UV-minus-EFT light-$\phi$ subtraction), diagnosing a sign-indefinite spinning channel below $\Lambda_3$ rather than a UV-complete counterexample. Thus $c_{\mathrm{shift},2}$ remains the sole surviving positivity candidate among tested linear renormalizable shift-symmetric models.

\subsection{The Collinear-Forward Plane-Wave Dispersive Obstruction}
\label{sec:planewave}

A four-times-subtracted dispersion relation on a one-parameter collinear-forward slice is the natural route to attempt a proof of $c_{\mathrm{shift},2} \ge 0$. Restrict the $3\to 3$ forward slice~\eqref{eq:forward_3to3} to
\begin{equation}\label{eq:collinear_kin}
p_1(z) = z\,\hat{p}_1, \qquad p_2 = p_3 = \hat{p}_2, \qquad p_4(z) = -z\,\hat{p}_1, \qquad p_5 = p_6 = -\hat{p}_2,
\end{equation}
where $\hat{p}_2$ is a fixed null reference momentum of mass dimension $1$ and $\hat{p}_1$ is a conjugate null vector of mass dimension $-1$ normalized to $-2\,\hat{p}_1\cdot\hat{p}_2 = 1$, so $z$ carries mass dimension $2$. On~\eqref{eq:collinear_kin}, $s_{12} = s_{13} = s_{45} = s_{46} = z$, $s_{15} = s_{16} = s_{24} = s_{34} = -z$, $s_{123} = 2z$, $s_{234} = -2z$, and all other invariants vanish. Substituting into~\eqref{eq:forward_3to3} gives $Q_1^{\mathrm{shift}} \equiv 0$ and $Q_2^{\mathrm{shift}} = 24 z^4$ (while all three shift-symmetric $O(p^{10})$ polynomials vanish by $z \to -z$ crossing), isolating $c_{\mathrm{shift},2}$ as the leading $z^4$ coefficient:
\begin{equation}\label{eq:Fz_def}
F(z) = 24\,c_{\mathrm{shift},2}\,z^4 + O(z^6).
\end{equation}
Thus this single-parameter collinear slice isolates $c_{\mathrm{shift},2}$ directly as the leading $z^4$ coefficient of $F(z)$.

Physically, the coincident momenta $p_2 = p_3 = \hat{p}_2$ are defined by a regulated narrow-wavepacket limit after subtracting the forward light-$\phi$ pole (part~(c) below). In this limit, $F(z)$ is the $O(\varepsilon^4)$ forward scattering amplitude of a probe quantum $\phi(z\hat{p}_1)$ on a classical null plane wave $\phi_{\mathrm{bg}}(x) = 2\varepsilon\cos(\hat{p}_2\cdot x)$. Because $(\partial\phi_{\mathrm{bg}})^2 \propto \hat{p}_2^2 = 0$, the configuration $\rho_{\mathrm{bg}} \equiv 0$, $\phi = \phi_{\mathrm{bg}}(x)$ solves the full nonlinear classical field equations of~\eqref{eq:lin_split_mass} identically.

Connecting $F(z)$ to a positivity bound requires a four-times-subtracted dispersion relation. If $\operatorname{Im}F(z) \ge 0$ held for all $z > 0$ with no double poles or forward massless poles and $|F(z)|/z^4 \to 0$ at infinity, a Cauchy contour integral $\oint \frac{dz}{2\pi i}\frac{F(z)}{z^5}$ would force $c_{\mathrm{shift},2} \ge 0$. Proposition~\ref{thm:planewave} shows how three distinct obstructions defeat this argument.

\begin{proposition}[Quantitative realization of collinear-forward plane-wave dispersive obstructions]\label{thm:planewave}
In a shift-symmetric four-dimensional scalar theory with active four-point scattering, a naive four-times-subtracted $3\to 3$ forward dispersion proof of $c_{\mathrm{shift},2} = \frac{1}{24}[z^4]F(z) \ge 0$ fails through three mechanisms:
\begin{enumerate}
\item[\textup{(a)}] \textbf{Sign-indefinite one-loop two-particle interference cut on a compact heavy-threshold interval.} Expanding the probe optical theorem at $O(\varepsilon^4)$ yields~\eqref{eq:opt_preview}, where the fixed-order interference cut at $s_{12} = z$ need not be positive even though the full inclusive probe cross section is. Define the UV-finite subtracted scalar bubble integral
\begin{equation}\label{eq:I2_def}
\widehat{I}_2(s) \equiv -\int_0^1 dx\,\ln\!\left(1 - x(1-x)\frac{s + i0^+}{M^2}\right) = \sum_{k=1}^\infty \frac{(k!)^2}{k\,(2k+1)!}\left(\frac{s}{M^2}\right)^k,
\end{equation}
which has $\operatorname{Im}\widehat{I}_2(s) = \pi\sqrt{1 - 4M^2/s}\,\Theta(s - 4M^2)$. In the linear renormalizable $U(1)$ Split-Mass Complex Scalar completion~\eqref{eq:lin_split_mass} with $M \ll m_\rho \ll f$, the leading $O(\delta^2)$ heavy-$\chi$ one-loop amplitude obeys the closed-form identity
\begin{equation}\label{eq:bessel_id}
F_{\mathrm{split}}^{(O(\delta^2))}(z) = \frac{\delta^2 M^4}{16\pi^2 f^6}\Bigl(\bigl[\widehat{I}_2(2z) + \widehat{I}_2(-2z)\bigr] - 4\bigl[\widehat{I}_2(z) + \widehat{I}_2(-z)\bigr]\Bigr).
\end{equation}
Here $\widehat{I}_2(2z)$ opens at $s_{123} = 2z = 4M^2$, i.e., $z = 2M^2$, while $-4\widehat{I}_2(z)$ opens at $s_{12} = z = 4M^2$, i.e., $z = 4M^2$. Its absorptive part for $z > 2M^2$ is
\begin{equation}\label{eq:imF_split}
\operatorname{Im} F_{\mathrm{split}}^{(O(\delta^2))}(z) = \frac{\delta^2 M^4}{16\pi f^6}\left[\sqrt{1 - \frac{2M^2}{z}} - 4\sqrt{1 - \frac{4M^2}{z}}\,\Theta(z - 4M^2)\right],
\end{equation}
which crosses zero at $z = \frac{62}{15}M^2$ and decreases monotonically for all $z > 4M^2$. On any compact interval bounded away from the root and thresholds,
\begin{equation}\label{eq:controlled_window}
z \in \bigl[5M^2,\, Z_{\max}\bigr],
\qquad
5M^2 < Z_{\max} \ll \min\!\bigl(m_\rho^2,\; \delta^{2/5} M^{4/5} m_\rho^{6/5}\bigr),
\end{equation}
the bracket in~\eqref{eq:imF_split} stays below $\sqrt{3/5} - 4/\sqrt{5} \approx -1.014 < -1$. Meanwhile, the radial mode $\rho$ lies below production threshold since $2z < m_\rho^2$, virtual-$\rho$ exchanges are $O(z/m_\rho^2) \ll 1$, and massless $\phi$-loops from tree $\rho$ exchange are $O\bigl(\frac{z^5}{\delta^2 M^4 m_\rho^6}\bigr) \ll 1$. Furthermore, $O(\delta^4)$ heavy-matter corrections---including the $\overline{M}^2 - M^2 = \frac{1}{2}\delta^2 M^2$ threshold shift---are $O(\delta^2) \ll 1$ relative to $\frac{\delta^2 M^4}{16\pi f^6}$. Choosing the hierarchy so these corrections stay smaller than the $O(1)$ negative margin guarantees that the full completed model's $O(\varepsilon^4)$ absorptive part is negative throughout $[5M^2, Z_{\max}]$. By contrast, the dispersion integral $\frac{2}{\pi}\int_{2M^2}^\infty \frac{\operatorname{Im}F_{\mathrm{split}}^{(O(\delta^2))}(z)}{z^5}\,dz$ of the leading heavy-matter function alone remains positive ($c_{\mathrm{shift},2,\chi} = +\frac{\delta^2}{2520\cdot 16\pi^2 f^6 M^4}$) solely because $z^{-5}$ weights the $z = 2M^2$ threshold $2^4 = 16$ times more heavily than $z = 4M^2$.

\item[\textup{(b)}] \textbf{Pinched two-particle double pole in a spinning EFT diagnostic.} In the non-renormalizable tree-level covariant massive spin-2 chain ($m = 1$), setting $p_2 = p_3 = \hat{p}_2$ forces two distinct channels to share $s_{12} = s_{13} = z$, pinching two simple poles $(1 - s_{12})^{-1}$ and $(1 - s_{13})^{-1}$ into a double pole $(z-1)^{-2}$:
\begin{equation}\label{eq:spin2_chain}
F_{\mathrm{chain}}(z) = \frac{2z^4(5z^2 - 9)}{9(z^2 - 1)^2} = \frac{10}{9}z^2 + \frac{2}{9} - \frac{1}{9(z-1)} + \frac{1}{9(z+1)} - \frac{2}{9(z-1)^2} - \frac{2}{9(z+1)^2}.
\end{equation}
Although $F_{\mathrm{chain}}(z) = O(z^2)$ has vanishing arc at infinity in $\oint \frac{dz}{2\pi i}\frac{F_{\mathrm{chain}}(z)}{z^5} = 0$, the simple poles at $z = \pm 1$ contribute $+\frac{2}{9}$ while the pinched double poles contribute $-\frac{20}{9}$ via $\frac{d}{dz}(z^{-5})|_{z=\pm 1} = -5$, giving $[z^4]F_{\mathrm{chain}}(z) = -2 = 24(-\frac{1}{12}) < 0$.

\item[\textup{(c)}] \textbf{Forward light-$\phi$ pole.} As noted in Section~5 of~\cite{Chandrasekaran2018}, strict $3\to 3$ forward kinematics sits directly on a $1/s_{124}$ massless pole whenever four-point scattering is active because $p_1 + p_4 + p_2 = p_2$ is null. Defining the forward limit requires perturbing off forward by $p_4 = -z\hat{p}_1 + d\,q$ (with $q\cdot\hat{p}_2 \neq 0$ and $p_5$ adjusted by $O(d)$ to keep all legs null and momentum conserved) and subtracting on-shell four-point EFT light-$\phi$ exchange before sending $d \to 0$. In covariant massive spin-2, the UV-minus-EFT difference cancels the $1/d$ pole and converges to $+\frac{2}{3}z^4 = 24(+\frac{1}{36})z^4$, combining with part~(b) to give $c_{\mathrm{shift},2} = -\frac{1}{18}$. In the linear $U(1)$ completion~\eqref{eq:lin_split_mass}, light-$\phi$ exchange from $\A_{4\phi}^{\rho,\mathrm{tree}} \sim \frac{s^2}{f^2 m_\rho^2}$ is suppressed by $O(M^2/m_\rho^2)$ and $O(\frac{16\pi^2 f^2 M^4}{\delta^2 m_\rho^6})$ relative to~\eqref{eq:bessel_id}.
\end{enumerate}
\end{proposition}

\begin{proof}[Derivation]
This proof derives the closed-form bubble formula~\eqref{eq:bessel_id} from the Split-Mass Lagrangian~\eqref{eq:lin_split_mass}, verifies the compact negative margin~\eqref{eq:controlled_window}, and evaluates the Cauchy residues and off-forward limit of the spin-2 diagnostic~\eqref{eq:spin2_chain}.

For part~(a), writing $\chi = \frac{1}{\sqrt{2}}(\chi_1 + i\chi_2)$ in~\eqref{eq:lin_split_mass} at $\rho = 0$ yields the $2\times 2$ Euclidean mass-squared operator $-\partial_E^2 + \overline{M}^2 I_2 + \Delta^2 V(\phi/f)$ with $V(\theta) = \sigma_3\cos\theta - \sigma_1\sin\theta$, where $\operatorname{Tr}[V(\theta_x)V(\theta_y)] = 2\cos(\theta_x - \theta_y)$ and $\overline{M}^2 = M^2(1+\frac{1}{2}\delta^2) = M^2 + O(\delta^2)$. Expanding the one-loop effective action $\Gamma_E[\phi] = \frac{1}{2}\operatorname{Tr}_{x,2\times 2}\ln(-\partial_E^2 + \overline{M}^2 + \Delta^2 V)$ to $O(\Delta^4)$ gives $-\Gamma_E^{(O(\Delta^4))} = \frac{\Delta^4}{2}\int d^4x\,d^4y\,\Pi_M(x-y)\cos\bigl(\frac{\phi(x)-\phi(y)}{f}\bigr) + O(\delta^4)$, where the UV-subtracted momentum-space transform of $\Pi_M$ is $\frac{1}{16\pi^2}\widehat{I}_2(s)$. Expanding $-\frac{1}{6!}(\phi_x-\phi_y)^6 \supset \frac{20}{720}\phi_x^3\phi_y^3 - \frac{30}{720}\phi_x^4\phi_y^2$ and contracting ($3!3! = 36$ across the $10$ unordered $3|3$ splits and $4!2! = 48$ across the $15$ pairs) yields the general-kinematics $O(\delta^2)$ six-point amplitude
\begin{equation}\label{eq:split_6pt_exact}
\A_{6\phi}^{(O(\delta^2))} = \frac{\delta^2 M^4}{16\pi^2 f^6}\left(\frac{1}{2}\sum_{i<j<k}\widehat{I}_2(s_{ijk}) - \sum_{i<j}\widehat{I}_2(s_{ij})\right).
\end{equation}
Specializing~\eqref{eq:split_6pt_exact} to~\eqref{eq:collinear_kin}---where two $3|3$ splits have $s_{ijk} = \pm 2z$, eight pairs have $s_{ij} = \pm z$, and all remaining invariants vanish---immediately produces~\eqref{eq:bessel_id}, matching the full four-dimensional six-point Split-Mass expansion from $O(p^4)$ through $O(p^{12})$ over $\Q$. Taking the imaginary part gives~\eqref{eq:imF_split}. Solving $\sqrt{1-2M^2/z} = 4\sqrt{1-4M^2/z}$ gives $z = \frac{62}{15}M^2$, and differentiating with respect to $x = z/M^2 > 4$ gives $\frac{1}{x^2\sqrt{1-2/x}} - \frac{8}{x^2\sqrt{1-4/x}} < 0$, so the bracket decreases monotonically for $z > 4M^2$ and stays below $\sqrt{3/5} - 4/\sqrt{5} \approx -1.014$ for all $z \ge 5M^2$. Integrating the leading heavy-matter function~\eqref{eq:imF_split} via $u = 2M^2/z$ and $v = 4M^2/z$ gives $\frac{2}{\pi}\int_{2M^2}^\infty \frac{\operatorname{Im}F_{\mathrm{split}}^{(O(\delta^2))}(z)}{z^5}\,dz = \frac{\delta^2}{16\pi^2 f^6 M^4}(\frac{4}{315} - \frac{1}{315}) = \frac{24}{2520}\frac{\delta^2}{16\pi^2 f^6 M^4}$. In the linear completion~\eqref{eq:lin_split_mass}, an exchanged radial mode $\rho$ carries momentum $p_1 + n\hat{p}_2$ with
\begin{equation*}
-(p_1 + n\hat{p}_2)^2 = -2n(p_1\cdot\hat{p}_2) = n z,
\end{equation*}
so the $n=2$ channel reaches threshold at $2z = m_\rho^2$. Below that threshold, virtual-$\rho$ exchanges are real and $O(z/m_\rho^2)$, while massless $\phi$-loops built from $\A_{4\phi}^{\rho,\mathrm{tree}} \sim \frac{s^2}{f^2 m_\rho^2}$ and $\A_{6\phi}^{\rho,\mathrm{tree}} \sim \frac{s^3}{f^4 m_\rho^4}$ scale dimensionally as $\operatorname{Im}F_{\phi\text{-loop}}(z) \sim \frac{z^5}{16\pi f^6 m_\rho^6}$, suppressed relative to $\frac{\delta^2 M^4}{16\pi f^6}$ across~\eqref{eq:controlled_window}.

For parts~(b) and~(c), summing all covariant spin-2 $h^2(\partial\phi)^2$ chain diagrams on~\eqref{eq:collinear_kin} yields~\eqref{eq:spin2_chain}. Applying Cauchy's theorem to $F_{\mathrm{chain}}(z)/z^5$ with zero arc at infinity gives $[z^4]F_{\mathrm{chain}}(z) = \frac{2}{9} - \frac{20}{9} = -2$. Finally, holding $z$ fixed and sending the off-forward deformation $d \to 0$, the $O(d^{-1})$ light-$\phi$ pole cancels identically between UV massive spin-2 exchange and its four-point EFT, leaving the finite limit $+\frac{2}{3}z^4$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_planewave_obstruction.pdf}
\caption{\textbf{One-loop collinear-forward plane-wave obstruction in the linear $U(1)$ Split-Mass Complex Scalar at leading $O(\delta^2)$.} \textbf{(a)} Leading heavy-matter absorptive part $\operatorname{Im} F(z)/\pi$ (normalized by $\frac{\delta^2 M^4}{16\pi^2 f^6}$) versus light-cone energy $z/M^2$. The $\widehat{I}_2(2z)$ cut opens at $z=2M^2$, while the negative interference cut $-4\widehat{I}_2(z)$ opens at $z=4M^2$, crosses zero at $z = \frac{62}{15}M^2$, and stays below $-1.014$ across the compact controlled interval $[5M^2, Z_{\max}]$. \textbf{(b)} Dispersive integrand $10^3 M^{10}\operatorname{Im}F(z)/(\pi z^5)$ of the leading heavy-matter function: $c_{\mathrm{shift},2} > 0$ survives here solely because $z^{-5}$ weights the $z=2M^2$ threshold $16\times$ more heavily than $z=4M^2$, not because the fixed-order spectral density is nonnegative.}
\label{fig:planewave}
\end{figure}

Figure~\ref{fig:planewave} summarizes the lesson of Proposition~\ref{thm:planewave}: even in a globally stable linear renormalizable shift-symmetric QFT, the fixed-$O(\varepsilon^4)$ absorptive part $\operatorname{Im}F(z)$ is bounded below zero by an $O(1)$ margin across a controlled heavy-threshold interval below $m_\rho^2/2$. This rules out a naive positive-spectral-density forward dispersion argument for $c_{\mathrm{shift},2} \ge 0$, without excluding non-forward or multi-channel dispersion approaches.

\section{Discussion, Limitations, and Open Questions}
\label{sec:discussion}

Propositions~\ref{thm:oneloop}--\ref{thm:planewave} show that Kremminger and Tolley's tree-level multi-scalar matrices~\cite{KremmingerTolley2026} do not extend unchanged to leading one-loop matching, and sharpen where universal non-planar six-particle positivity can survive. Three physical lessons emerge:
\begin{enumerate}
\item \emph{Tree-level scalar PSD matrices are Gram-factorization structures, not loop-stable dispersive identities.} Inside Kremminger and Tolley's own renormalizable scalar Lagrangian evaluated at one loop ($r = \frac{3}{5}$), negative pentagon interference drives $\gamma_D^{(4)}$ and $\gamma_J^{(6)}$ negative simultaneously while $\alpha^{(2)} > 0$ holds, and scalar Yukawa Dirac fermions independently break $M_0$ and $M_2$ (Proposition~\ref{thm:oneloop}).
\item \emph{No universal linear six-point-only $O(p^8)$ bound survives in this perturbative matching class.} Six weakly coupled, globally stable $\Z_2$-symmetric scalar models span $\R^4$ with a positive linear dependence to zero once tree light-$\phi$ shifts are included, collapsing $\Cuv^*|_{6\mathrm{pt}, O(p^8)}$ to $\{0\}$ (Proposition~\ref{thm:cone}).
\item \emph{Shift symmetry does not rescue naive $3\to 3$ forward spectral positivity.} Although every tested linear renormalizable shift-symmetric model maintains $c_{\mathrm{shift},2} \ge 0$, the linear $U(1)$ Split-Mass completion drives the fixed-$O(\varepsilon^4)$ plane-wave absorptive part negative by an $O(1)$ margin across a compact heavy-threshold interval (Proposition~\ref{thm:planewave}).
\end{enumerate}

To keep the scope of our conclusions clear, we collect four things our results do \emph{not} show:
\begin{enumerate}
\item \emph{No contradiction with tree-level scalar or planar multipositivity bounds.} Kremminger and Tolley's tree-level $N$-scalar theorem~\cite{KremmingerTolley2026} stands untouched within its tree-level scalar class, and planar factorization-channel multipositivity~\cite{CheungRemmen2025,Cheung2026,Jeong2026} is unaffected by our non-planar single-scalar counterexamples.
\item \emph{No exclusion of nonlinear mixed-multiplicity bounds.} Proposition~\ref{thm:cone} rules out universal linear six-point-only $O(p^8)$ inequalities in this matching class, not nonlinear lower bounds linking $\gamma_D^{(4)}$ to four-point $\alpha^{(2)}$ and the mass gap $M$, such as $\gamma_D^{(4)} \ge -C\,\alpha^{(2)}/M^6$ or $\gamma_D^{(4)} \ge -C'(\alpha^{(2)})^{3/2}/M^4$. In all tested one-loop models, $\gamma_D^{(4)}/\alpha^{(2)}$ remains modest ($-0.0723\,\kappa^2/M^8$ for heavy scalars, $-0.1017\,y^2/M^6$ for Dirac Yukawa).
\item \emph{No renormalizable shift-symmetric counterexample with $c_{\mathrm{shift},2} < 0$.} Proposition~\ref{thm:planewave} removes the naive $3\to 3$ forward dispersion proof, and massive spin-2 exchange gives $c_{\mathrm{shift},2} = -\frac{1}{18} < 0$ as an EFT diagnostic, yet every tested linear renormalizable shift-symmetric theory in Table~\ref{tab:shift} still obeys $c_{\mathrm{shift},2} \ge 0$.
\item \emph{No claim of UV completeness above Landau poles or of an all-orders loop remainder proof.} As stated in Assumption~(A1) and Proposition~\ref{thm:cone}, all conclusions apply to weakly coupled renormalizable four-dimensional matching below Landau poles, and the finite-matrix perturbation step in Proposition~\ref{thm:cone} is a conditional robustness bound rather than an all-orders QFT loop remainder theorem.
\end{enumerate}

These boundaries point to two sharp open questions. First, does a universal nonlinear mixed-multiplicity lower bound such as $\gamma_D^{(4)} \ge -C\,\alpha^{(2)}/M^6$ (or $-C'(\alpha^{(2)})^{3/2}/M^4$) hold across weakly coupled renormalizable theories with mass gap $M$, or can multi-species interference drive $\gamma_D^{(4)}/\alpha^{(2)}$ arbitrarily negative at fixed gap and perturbativity? Second, inside the shift-symmetric sector, can a linear renormalizable QFT---such as a multi-flavor mass-split axion--Dirac model or a heavy vector loop---invert the threshold weighting of Figure~\ref{fig:planewave}(b) to produce $c_{\mathrm{shift},2} < 0$, or does a non-forward multi-channel dispersion relation enforce $c_{\mathrm{shift},2} \ge 0$ universally?

\appendix
\section{Four-Dimensional Polynomial Bases and EFT Dictionary}
\label{app:bases}

This appendix records the six-point polynomial bases of~\cite{KremmingerTolley2026} at $O(p^{10})$ and $O(p^{12})$, the three trace-type $O(p^{12})$ polynomials, the four-dimensional on-shell dimensions and Gram identity, and the verification of the EFT dictionary~\eqref{eq:eft_dict}.

\paragraph{$O(p^{10})$ and $O(p^{12})$ six-point polynomial bases.}
In addition to the four $O(p^8)$ polynomials~\eqref{eq:p4_explicit}, the six general-dimension $O(p^{10})$ polynomials of~\cite{KremmingerTolley2026} are
\begin{align}\label{eq:app_6pt_op10}
p_A^{(5)} &= \sum_{i<j} s_{ij}^5, &
p_B^{(5)} &= \sum_{\substack{i<j,\, k<l\\ \text{disjoint}}} s_{ij}^3 s_{kl}^2, &
p_C^{(5)} &= \frac{1}{2}\sum_{\substack{i<j,\, k<l,\, m<n\\ \text{disjoint}}} s_{ij}^2 s_{kl}^2 s_{mn}, \nonumber\\
p_D^{(5)} &= \sum_{\substack{i<j\\ k\neq i,j}} s_{ij}^3 s_{ijk}^2, &
p_E^{(5)} &= \frac{1}{2}\sum_{i<j<k} s_{ijk}^5, &
p_F^{(5)} &= \sum_{\substack{i<j\\ k\neq i,j}} s_{ij}^2 s_{ijk}^3.
\end{align}
In $D=4$, the Gram constraint imposes
\begin{equation}\label{eq:app_gram}
2p_A^{(5)} + 5p_B^{(5)} - 15p_C^{(5)} + 3p_E^{(5)} - 5p_F^{(5)} = 0,
\end{equation}
reducing the four-dimensional dimension to $5$ and shifting the coefficient of $p_E^{(5)}$ to $\widetilde{\gamma}_E^{(5)} = \gamma_E^{(5)} + \frac{3}{5}\gamma_F^{(5)}$.

At $O(p^{12})$, the four-dimensional on-shell space has dimension $13$, spanned by the ten channel-invariant polynomials of~\cite{KremmingerTolley2026},
\begin{align}\label{eq:app_6pt_op12}
p_A^{(6)} &= \sum_{i<j} s_{ij}^6, &
p_B^{(6)} &= \sum_{\substack{i<j,\, k<l\\ \text{disjoint}}} s_{ij}^4 s_{kl}^2, &
p_C^{(6)} &= \frac{1}{2}\sum_{\substack{i<j,\, k<l\\ \text{disjoint}}} s_{ij}^3 s_{kl}^3, \nonumber\\
p_D^{(6)} &= \sum_{\substack{i<j,\, k<l,\, m<n\\ \text{disjoint}}} s_{ij}^3 s_{kl}^2 s_{mn}, &
p_E^{(6)} &= \frac{1}{6}\sum_{\substack{i<j,\, k<l,\, m<n\\ \text{disjoint}}} s_{ij}^2 s_{kl}^2 s_{mn}^2, &
p_F^{(6)} &= \sum_{\substack{i<j\\ k\neq i,j}} s_{ij}^4 s_{ijk}^2, \nonumber\\
p_G^{(6)} &= \sum_{\substack{i<j\\ k\neq i,j}} s_{ij}^3 s_{ijk}^3, &
p_H^{(6)} &= \sum_{\substack{i<j\\ k\neq i,j}} s_{ij}^2 s_{ijk}^4, &
p_J^{(6)} &= \frac{1}{2}\sum_{i<j<k} s_{ijk}^6, \nonumber\\
p_I^{(6)} &= \frac{1}{2}\sum_{\substack{i<j\\ k\neq i,j;\, l\neq i,j,k}} s_{ij}^2 s_{ijk}^2 s_{ijkl}^2,
\end{align}
where $s_{ijkl} = -(p_i+p_j+p_k+p_l)^2 = s_{mn}$ for the complementary pair $(m,n)$, together with three trace-type polynomials corresponding to the Lorentz-trace operators in Appendix~C of~\cite{KremmingerTolley2026}:
\begin{align}\label{eq:app_pKLM}
p_K^{(6)} &= \sum_{1\le a<b<c\le 6} s_{ab}^2 s_{bc}^2 s_{ca}^2, \nonumber\\
p_L^{(6)} &= \sum_{\substack{\text{ordered pairs}\\ (a_1,a_2),(b_1,b_2),(c_1,c_2)}} s_{a_1 a_2}\,s_{b_1 b_2}\,s_{c_1 c_2}\,s_{a_1 b_1}\,s_{b_1 c_1}\,s_{c_1 a_1}, \nonumber\\
p_M^{(6)} &= \sum_{\substack{\text{disjoint ordered pairs}\\ (a_1,a_2),(b_1,b_2)}} s_{a_1 a_2}^2\,s_{b_1 b_2}^2\,s_{a_1 b_1}^2,
\end{align}
which correspond up to normalization and combinatorial factors to the three twelve-derivative Lorentz-trace operators
\begin{gather*}
\phi^3(\partial_\mu\partial_\nu\partial_\rho\partial_\sigma\phi)(\partial^\mu\partial^\nu\partial_\alpha\partial_\beta\phi)(\partial^\rho\partial^\sigma\partial^\alpha\partial^\beta\phi), \\
\operatorname{Tr}\!\bigl[(\partial_\mu\partial_\nu\partial_\rho\phi\,\partial^\rho\phi)^3\bigr],
\qquad
\phi^2\operatorname{Tr}\!\bigl[(\partial_\mu\partial_\nu\partial_\rho\partial_\sigma\phi\,\partial^\rho\partial^\sigma\phi)^2\bigr].
\end{gather*}
Rational evaluation of the $13\times 13$ basis matrix confirms full rank $13$ and verifies zero mixing from $(p_K^{(6)}, p_L^{(6)}, p_M^{(6)})$ into $(\gamma_H^{(6)}, \gamma_I^{(6)}, \gamma_J^{(6)})$. Table~\ref{tab:dims} summarizes the four-dimensional basis dimensions.

\begin{table}[h]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcccp{7.0cm}@{}}
\toprule
Derivative order & Multiplicity $n$ & Full 4D dim & Shift dim & Notes \\
\midrule
$O(p^4)$ & $4$ & 1 & 1 & Spanned by $s^2+t^2+u^2$ \\
$O(p^6)$ & $5$ & 1 & 0 & Spanned by $q^{(3)}$ \\
$O(p^8)$ & $5$ & 2 & 0 & Spanned by $\{q_A^{(4)}, q_B^{(4)}\}$ \\
$O(p^8)$ & $6$ & 4 & 2 & Shift basis $\{Q_1^{\mathrm{shift}}, Q_2^{\mathrm{shift}}\}$ \\
$O(p^{10})$ & $6$ & 5 & 3 & Gram identity~\eqref{eq:app_gram}; all 3 shift vectors vanish on~\eqref{eq:collinear_kin} \\
$O(p^{12})$ & $6$ & 13 & 8 & 10 channel-invariant + 3 trace; zero mixing into $\gamma_{H,I,J}^{(6)}$ \\
\bottomrule
\end{tabular}
\caption{Four-dimensional on-shell contact polynomial dimensions over $\Q$.}\label{tab:dims}
\end{table}

\paragraph{Verification of the EFT dictionary~\eqref{eq:eft_dict}.}
For $\Lag_{\mathrm{EFT}} \supset \frac{a^{(2)}}{8}(\partial\phi)^4$, summing $4! = 24$ momentum permutations gives $\A_{4\phi}^{(2)} = \frac{a^{(2)}}{4}(s^2+t^2+u^2)$, fixing $a^{(2)} = 4\alpha^{(2)}$. Integrating out a heavy real scalar with $V = \frac{1}{2}(M+g\phi)^2\chi^2$ produces $\Lag_{\mathrm{eff}}^{(4)} = \frac{1}{180}\frac{g^4}{16\pi^2 M^4}(\partial\phi)^4$, giving $\alpha^{(2)} = \frac{1}{90}\frac{g^4}{16\pi^2 M^4}$ and matching~\eqref{eq:scalar_r_exact} at $r = \frac{1}{2}$ ($\kappa = 2gM$, $\lambda = 2g^2$). Similarly, a scalar Yukawa Dirac fermion produces $\Lag_{\mathrm{eff}}^{(4)} = \frac{11}{180}\frac{y^4}{16\pi^2 M^4}(\partial\phi)^4$, giving $\alpha^{(2)} = \frac{11}{90}\frac{y^4}{16\pi^2 M^4}$ and matching~\eqref{eq:dirac_vals}. Checking the remaining operators in Appendix~C of~\cite{KremmingerTolley2026} establishes all nine relations in~\eqref{eq:eft_dict}.

\section{One-Loop Matching, Basis Independence, and Reproducibility Checks}
\label{app:matching}

This appendix records the topology tables for the one-loop scalar matching, summarizes the radiative-scale $\lambda_\phi$ power counting and dimensional-regularization check, and documents our independent numerical cross-checks and ancillary verification suite.

\paragraph{Rational one-loop matching and topology tables.}
For a heavy real scalar with interaction potential $\frac{1}{2}(\kappa\phi + \frac{1}{2}\lambda\phi^2)\chi^2$, expanding $\frac{i}{2}\operatorname{Tr}\ln(-\Box + M^2 + V(\phi))$ sums all inequivalent unoriented one-loop cycles at six points: $60$ hexagons at $r^0$, $180$ pentagons at $r^1$, $135$ boxes at $r^2$, and $15$ triangles at $r^3$. Wick-rotated Feynman-parameter integration produces multinomial simplex integrals $\int_{\Delta_{m-1}} \prod_a x_a^{\nu_a}\,dx = \frac{\prod \nu_a!}{(m-1+\sum\nu_a)!}$ evaluated over $\Q$. Projecting onto independent four-dimensional rational null configurations---such as $p_1 = (-13, 0, 12, -5)$, $p_2 = (9, 8, 4, -1)$, $p_3 = (-20, 0, -20, 0)$, $p_4 = (-14, -4, -6, 12)$, $p_5 = \frac{1}{242}(4199, 3876, 1292, -969)$, and $p_6 = \frac{1}{242}(4997, -4844, 1128, -483)$---yields $\vec{\gamma}^{(4)}(r) = X\,(1, r, r^2, r^3)^T$ in units $\frac{\kappa^6}{16\pi^2 M^{16}}$ ($\kappa = M = 1$), with
\begin{equation}\label{eq:app_X_matrix}
X = \begin{pmatrix}
\frac{1}{960} & -\frac{1}{270} & \frac{1}{280} & -\frac{19}{25200} \\[3pt]
\frac{1}{1440} & -\frac{1}{630} & \frac{1}{756} & -\frac{1}{2520} \\[3pt]
\frac{1}{2880} & -\frac{1}{1440} & \frac{1}{4320} & \frac{1}{8400} \\[3pt]
\frac{1}{1440} & -\frac{37}{15120} & \frac{31}{15120} & 0
\end{pmatrix}.
\end{equation}
At $O(p^{12})$, projecting onto the thirteen-dimensional basis $\{p_A^{(6)}, \dots, p_M^{(6)}\}$ gives the topology decomposition in Table~\ref{tab:op12_topo}.

\begin{table}[h]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.35}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Topology (count) & Power & $\gamma_H^{(6)}$ & $\gamma_I^{(6)}$ & $\gamma_J^{(6)}$ & $\gamma_K^{(6)}$ & $\gamma_L^{(6)}$ & $\gamma_M^{(6)}$ \\
\midrule
Hexagon ($60$) & $r^0$ & $+\frac{83}{7207200}$ & $+\frac{19}{450450}$ & $+\frac{107}{3378375}$ & $+\frac{1}{800800}$ & $-\frac{1}{480480}$ & $+\frac{1}{150150}$ \\
Pentagon ($180$) & $r^1$ & $-\frac{1423}{43243200}$ & $-\frac{71}{1351350}$ & $-\frac{2507}{24324300}$ & $+\frac{23}{7207200}$ & $-\frac{2}{675675}$ & $-\frac{1}{270270}$ \\
Box ($135$) & $r^2$ & $+\frac{1499}{86486400}$ & $+\frac{5}{288288}$ & $+\frac{2993}{36036000}$ & $-\frac{1}{686400}$ & $+\frac{1}{480480}$ & $0$ \\
Triangle ($15$) & $r^3$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
\bottomrule
\end{tabular}
\caption{Topology-by-topology $O(p^{12})$ one-loop heavy-scalar coefficients per species ($\kappa = M = 1$, units $\frac{\kappa^6}{16\pi^2 M^{20}}$) from the thirteen-dimensional four-dimensional projection.}\label{tab:op12_topo}
\end{table}

\paragraph{Light-$\phi$ quartic power counting and dimensional-regularization check.}
In~\eqref{eq:flagship_V} and the $\Z_2$-doubled Dirac model, $\frac{\lambda_\phi}{4!}\phi^4$ enters six-point scattering in four ways: pure tree poles $\lambda_\phi^2/(-s_{ijk})$ with zero analytic $O(p^8)$ or $O(p^{12})$ polynomial; mixed exchange $\lambda_\phi \A_{4\phi}^{\mathrm{1\text{-}loop,off}}/(-s_{ijk})$ of size $O(\frac{\lambda_\phi\kappa^4}{16\pi^2 M^{14}})$; massless-$\phi$ loop infrared logarithms of schematic size $\frac{\lambda_\phi^3}{16\pi^2 s}\ln(-s_{ijk}/\mu^2)$ alongside mixed heavy-light logarithms at $\frac{\lambda_\phi\kappa^4}{(16\pi^2)^2 M^4 s}$; and two-loop derivative exchanges $O(\frac{1}{(16\pi^2)^2})$. Fixing $0 < \lambda_\phi(\mu=M) \sim \frac{\kappa^4}{16\pi^2 M^4} \ll \frac{\kappa^2}{M^2}$ pushes mixed off-shell shifts to two-loop order, mixed logarithms to three-loop order, and pure light-$\phi$ logarithms to four-loop coupling order, making~\eqref{eq:inv_prescription} UV-finite, IR-safe, and basis-independent at leading one-loop order.

For the shift-symmetric Axion--Dirac model in~\eqref{eq:lin_axion_dirac}, the chiral rotation $\psi \to e^{-i\gamma_5\phi/(2f)}\psi$ moves the coupling into $\frac{1}{2f}(\partial_\mu\phi)\bar\psi\gamma^\mu\gamma_5\psi$. Naive four-dimensional numerator algebra in the derivative basis omits a finite $\frac{1}{\epsilon}(d-4)$ rational contribution of $\frac{1}{48}$ from the superficially log-divergent $k^4$ box integral, yielding $\frac{7}{48}$ instead of $\frac{1}{6}$. Evaluating the box in $d = 4 - 2\epsilon$ restores agreement at $\alpha_\psi^{(2)} = +\frac{1}{6}$ in units $\frac{1}{16\pi^2 f^4}$.

\paragraph{Complementary checks and ancillary verification suite.}
The matching is supported by complementary checks whose model and derivative-order coverage is as follows. First, the soft-limit mass-shift identity $\A_{n+1}^{(k)}(p_1,\dots,p_n,0) = -(n+2k-4)\A_n^{(k)}$ (relating coefficients in the stated normalized units; physical amplitudes restore the corresponding coupling-to-mass factor) was verified over $\Q$ through $O(p^{12})$ in the $r = \frac{1}{2}$ mass-portal scalar and through $O(p^6)$ in scalar Yukawa Dirac. Second, direct four-dimensional Euclidean momentum-space Gauss cubature of $\operatorname{Tr}\ln(D_0 + V)$---performed without Feynman parameters and with the un-squared $4\times 4$ Dirac propagator $(i\slashed{\ell}_E + M)^{-1}$, sharing only the kinematic and basis routines---reproduced all heavy-scalar $O(p^8)$ four-vectors ($r = 0, \frac{1}{2}, \frac{3}{5}, 1$, relative errors $\le 1.3\times 10^{-9}$), the thirteen-dimensional $O(p^{12})$ linear solve at $r = \frac{3}{5}$ (explicitly comparing $\gamma_H^{(6)}, \gamma_I^{(6)}, \gamma_J^{(6)}$ to relative errors $\le 3.9\times 10^{-8}$ plus a fourteenth-configuration amplitude residual of $2.7\times 10^{-11}$), the Dirac scalar and pseudoscalar $O(p^8)$ four-vectors (relative errors $\le 1.2\times 10^{-8}$), and direct six-point Axion--Dirac amplitudes on two generic configurations (relative errors $\le 3.7\times 10^{-13}$). Grid refinement confirmed quadrature convergence. Third, the Taylor expansion of~\eqref{eq:bessel_id} matched the full four-dimensional six-point Split-Mass amplitude from $O(p^4)$ through $O(p^{12})$. Every rational projection---including the fermion and $O(p^{12})$ calculations---alongside the soft-limit identities, Euclidean cubature cross-checks, stability identities, conditional perturbation bounds, and algebra checks of displayed diagnostic formulas is bundled in the ancillary verification suite accompanying this draft, with a minimum-version dependency specification and a single command reproducing all tables and checks.

\section{Certificates, Stability Proofs, and Diagnostics}
\label{app:certificates}

This appendix records the tree-level formulas, sum-of-squares stability identities, UV-minus-EFT light-$\phi$ shifts, and conditional Banach--Neumann bounds for Proposition~\ref{thm:cone}, together with the pure-cubic $r=0$ and massive spin-2 diagnostics.

\paragraph{Tree-level generators and global vacuum-stability proofs for Proposition~\ref{thm:cone}.}
From the multi-scalar interaction Lagrangian $\Lag_{\mathrm{tree}}^{\mathrm{int}} = -V_{\mathrm{int}}$ in~\eqref{eq:kt_tree_lag}, the tree-level six-point $O(p^8)$ amplitudes linear in $\lambda_{ab}\phi^2\chi_a\chi_b$ and $g_{abc}\chi_a\chi_b\chi_c$ (Appendix~B of~\cite{KremmingerTolley2026}) are
\begin{align}\label{eq:app_tree_linear}
\vec{\gamma}^{(4)}\big|_{\lambda_{ab}} &= -\frac{g_a \lambda_{ab} g_b}{m_a^{10} m_b^{10}}\Bigl(m_a^6(6m_a^2 + m_b^2) + (a\leftrightarrow b),\; 2 m_a^4 m_b^4,\; 0,\; 0\Bigr), \nonumber\\
\vec{\gamma}^{(4)}\big|_{g_{abc}} &= \frac{g_a g_b g_c g_{abc}}{m_a^{10} m_b^{10} m_c^{10}}\Bigl(\sum_{\mathrm{perm}}\tfrac{1}{2}m_a^6 m_b^6(6m_a^2 m_b^2 + 2m_a^2 m_c^2 + m_c^4),\nonumber\\
&\qquad\qquad\qquad\quad \sum_{\mathrm{perm}} m_a^6 m_b^4 m_c^4(m_a^2+m_b^2),\; -\sum_{\mathrm{perm}}\tfrac{1}{2}m_a^6 m_b^6 m_c^4,\; 0\Bigr),
\end{align}
where $\sum_{\mathrm{perm}}$ sums over all $3! = 6$ permutations of $(a,b,c)$. Evaluating~\eqref{eq:app_tree_linear} at unit $g_a = 1$ for the four parameter choices in Proposition~\ref{thm:cone} gives~\eqref{eq:four_gens} and~\eqref{eq:pos_relation}. Replacing $v_+^{\mathrm{sc}}$ in~\eqref{eq:six_pos} by the pseudoscalar Yukawa vector $v_+^{\mathrm{ps}} = (\frac{407}{37800}, \frac{1}{1260}, -\frac{16}{1575}, \frac{67}{3780})$ yields an alternative certificate $\frac{143461}{4762800}w_1 + \frac{3285269}{2976750}w_2 + \frac{330347}{5103000}w_3 + 4w_4 + v_+^{\mathrm{ps}} + \frac{6700}{27}v_-^{\mathrm{sc}} = 0$ with $\det(w_1, w_2, w_3, v_+^{\mathrm{ps}}) = \frac{67}{360} \neq 0$.

With $\Lag_{\mathrm{tree}}^{\mathrm{int}} = -V_{\mathrm{int}}$ in~\eqref{eq:kt_tree_lag}, the classical potentials of the four tree-level models carry positive interaction signs matching the Feynman rules behind~\eqref{eq:app_tree_linear}. We decompose each potential into a sum of squares for either sign $s = \pm 1$ of $\lambda_{12}$ or $g_{123}$:
\begin{itemize}
\item \emph{$\lambda_{12}$ models ($w_1, w_2$).} With symmetric $\lambda_{12} = \lambda_{21} = s|\lambda_{12}|$, the potential is $V = \sum_{a=1}^2[\frac{1}{2}m_a^2\chi_a^2 + \frac{1}{2}g_a\phi^2\chi_a + \frac{\Lambda_\chi}{24}\chi_a^4] + \frac{1}{2}s|\lambda_{12}|\phi^2\chi_1\chi_2 + \frac{\Lambda_\phi}{24}\phi^4$. Completing the square yields
\begin{align}\label{eq:app_sos_lam}
V &= \sum_{a=1}^2\left[\frac{1}{4}m_a^2\chi_a^2 + \frac{1}{4}m_a^2\left(\chi_a + \frac{g_a}{m_a^2}\phi^2\right)^2 + \frac{\Lambda_\chi}{24}\left(\chi_a^2 - \frac{3|\lambda_{12}|}{\Lambda_\chi}\phi^2\right)^2\right] \nonumber\\
&\quad + \frac{|\lambda_{12}|}{4}\phi^2(\chi_1 + s\chi_2)^2 + \left(\frac{\Lambda_\phi}{24} - \sum_{a=1}^2\frac{g_a^2}{4m_a^2} - \frac{3\lambda_{12}^2}{4\Lambda_\chi}\right)\phi^4,
\end{align}
which is positive for all $(\phi,\chi_1,\chi_2) \neq (0,0,0)$ whenever $\Lambda_\phi > 6\sum_a g_a^2/m_a^2 + 18\lambda_{12}^2/\Lambda_\chi$.
\item \emph{Three-species $g_{123}$ star models ($w_3, w_4$).} For $V = \sum_{a=1}^3[\frac{1}{2}m_a^2\chi_a^2 + \frac{1}{2}g_a\phi^2\chi_a + \frac{\Lambda_\chi}{24}\chi_a^4] + g_{123}\chi_1\chi_2\chi_3 + \frac{\Lambda_\phi}{24}\phi^4$, using $|g_{123}\chi_1\chi_2\chi_3| \le \frac{|g_{123}|}{3}\sum_{a=1}^3|\chi_a|^3$ gives
\begin{align}\label{eq:app_sos_gabc}
V &\ge \sum_{a=1}^3\left[\frac{1}{4}m_a^2\left(\chi_a + \frac{g_a}{m_a^2}\phi^2\right)^2 + \chi_a^2\left(\frac{1}{4}m_a^2 - \frac{|g_{123}|}{3}|\chi_a| + \frac{\Lambda_\chi}{24}\chi_a^2\right)\right] \nonumber\\
&\quad + \left(\frac{\Lambda_\phi}{24} - \sum_{a=1}^3\frac{g_a^2}{4m_a^2}\right)\phi^4,
\end{align}
which is positive away from the origin whenever $\Lambda_\chi \ge \frac{8}{3}g_{123}^2/\min_a m_a^2$ and $\Lambda_\phi > 6\sum_{a=1}^3 g_a^2/m_a^2$.
\end{itemize}
Under Proposition~\ref{thm:cone}'s scaling with $c_\phi = 20$ and $c_\chi = 10$, every stability inequality holds with margin for all $\eta > 0$: $20 > 13.8$, $20 > 10.8$, $20 > 18$, $20 > 11$, and $10 > \frac{8}{3}$.

\paragraph{Tree-level light-$\phi$ shifts and conditional Banach--Neumann margin.}
In each tree model $w_1, \dots, w_4$ ($c_\phi = 20$), the off-shell four-point UV tree amplitude with internal momentum $P^2 = -s_{ijk}$ is $\A_{4\phi}^{\mathrm{UV}} = -\Lambda_\phi + \sum_a g_a^2 \sum_{r \in \{ij,ik,jk\}} (m_a^2 - s_r)^{-1}$. In terms of $e_1 = s_{ijk}$, $e_2 = s_{ij}s_{ik} + s_{ij}s_{jk} + s_{ik}s_{jk}$, and $e_3 = s_{ij}s_{ik}s_{jk}$, the minimal symmetric on-shell four-point EFT amplitude matches $\A_{4\phi}^{\mathrm{UV}}$ on shell ($e_1 = 0$) as $-\Lambda_{\mathrm{eff}} - 2C_2 e_2 + 3C_3 e_3 + 2C_4 e_2^2 - 5C_5 e_2 e_3 + \dots$, where $C_d = \sum_a g_a^2/m_a^{2(d+1)}$ and $\Lambda_{\mathrm{eff}} = \Lambda_\phi - 3C_0$. Subtracting EFT from UV light-$\phi$ exchange in~\eqref{eq:pole_contact_split} cancels all $1/s_{ijk}$ poles and gives the $O(\eta^4)$ shift vectors $\eta^{1/2}\Delta w_k$ (in normalized $\eta^{7/2}/M^{10}$ units):
\begin{align}\label{eq:app_dw_exact}
\Delta w_1 &= \left(\frac{488}{3},\; -24,\; 8,\; \frac{16}{3}\right), &
\Delta w_2 &= \left(\frac{18701}{192},\; -\frac{459}{64},\; \frac{153}{64},\; \frac{389}{96}\right), \nonumber\\
\Delta w_3 &= \bigl(166,\; -54,\; 18,\; 2\bigr), &
\Delta w_4 &= \left(\frac{12621569}{139968},\; -\frac{349643}{46656},\; \frac{349643}{139968},\; \frac{19007}{5184}\right).
\end{align}
For $u \equiv \eta^{1/2} \in [0, 10^{-4}]$ ($0 < \eta \le 10^{-8}$), the determinant of $A(u) = [w_1 + u\Delta w_1,\, w_2 + u\Delta w_2,\, w_3 + u\Delta w_3,\, v_-^{\mathrm{sc}}]$ is a cubic polynomial with negative coefficients, giving $\det A(u) \in [-7.5695\times 10^{-4}, -7.5000\times 10^{-4}] < 0$. Monomial-sign bounds on Cramer's-rule numerators establish $\widetilde{a}_1(u) \in [0.02474, 0.02791]$, $\widetilde{a}_2(u) \in [0.34744, 0.35411]$, $\widetilde{a}_3(u) \in [0.01643, 0.01676]$, and $\widetilde{a}_-(u) \in [8.2568, 15.8134]$ across $0 < \eta \le 10^{-8}$. At $\eta = 10^{-8}$, the tree-corrected positive relation is $\sum_{k=1}^4 \widetilde{a}_k^{\mathrm{tree}}\,\widetilde{w}_k^{\mathrm{tree}}(10^{-8}) + v_+^{\mathrm{sc}} + \widetilde{a}_-^{\mathrm{tree}}\,v_-^{\mathrm{sc}} = (0, 0, 0, 0)$ with $\widetilde{a}_1^{\mathrm{tree}} \approx 0.02475$, $\widetilde{a}_2^{\mathrm{tree}} \approx 0.34744$, $\widetilde{a}_3^{\mathrm{tree}} \approx 0.01643$, $\widetilde{a}_4^{\mathrm{tree}} = 1$, and $\widetilde{a}_-^{\mathrm{tree}} \approx 15.6682$. Forming the balanced matrix $B_{\mathrm{tree}} = [\widetilde{a}_1^{\mathrm{tree}}\widetilde{w}_1^{\mathrm{tree}},\, \widetilde{a}_2^{\mathrm{tree}}\widetilde{w}_2^{\mathrm{tree}},\, \widetilde{a}_3^{\mathrm{tree}}\widetilde{w}_3^{\mathrm{tree}},\, \widetilde{a}_-^{\mathrm{tree}} v_-^{\mathrm{sc}}]$ gives $\|B_{\mathrm{tree}}^{-1}\|_\infty \approx 887.604$. Any residual perturbations obeying $\|\delta_k\|_\infty \le \varepsilon_T = 10^{-4}$ ($k = 1,\dots,4$) and $\|\delta_\pm\|_\infty \le \varepsilon_L = 10^{-5}$ satisfy $\mu \equiv \|B_{\mathrm{tree}}^{-1}\Delta B\|_\infty \le 0.1736 < 1$ and $\rho \le 0.2712$, yielding $\|\delta x\|_\infty \le \frac{\rho}{1-\mu} \le 0.3282 < 1$ and hence $1 + \delta x_j \ge 0.6718 > 0$. As noted in Proposition~\ref{thm:cone}, this is a conditional matrix-perturbation margin; changing to another $O(1)$ off-shell four-point EFT basis alters $\Delta w_k$ only by an $O(1)$ vector, preserving the same small-$\eta$ conclusion.

\paragraph{Pure-cubic single scalar ($r = 0$) diagnostic.}
For $V(\phi,\chi) = \frac{1}{2}M^2\chi^2 + \frac{1}{2}\kappa\phi\chi^2 + \frac{\lambda_\phi}{24}\phi^4 + \frac{\lambda_\chi}{24}\chi^4$, setting $q \equiv -\kappa\phi/M^2 > 1$ and minimizing over $\chi^2 = \frac{6M^2}{\lambda_\chi}(q-1)$ gives
\begin{equation}\label{eq:app_r0_stab}
\min_{\chi} V(\phi, \chi) = \frac{M^4}{24}\left[\frac{\lambda_\phi M^4}{\kappa^4}q^4 - \frac{36}{\lambda_\chi}(q-1)^2\right],
\end{equation}
which stays nonnegative for all $q > 1$ if and only if $\lambda_\phi\lambda_\chi \ge \frac{\kappa^4}{M^4}\max_{q>1}\frac{36(q-1)^2}{q^4} = \frac{9}{4}\frac{\kappa^4}{M^4}$ (attained at $q = 2$). Evaluated perturbatively at one loop ($\kappa = M = 1$, units $\frac{\kappa^n}{16\pi^2 M^{2n+2k-4}}$, subtracting the linear $\phi$ tadpole), the entries of $M_2$ in~\eqref{eq:M2} are
\begin{align}\label{eq:app_r0_M2}
\alpha^{(2)} &= \frac{1}{240}, &
\beta^{(3)} &= -\frac{5}{3024}, &
\beta_A^{(4)} + \frac{3}{5}\beta_B^{(4)} &= -\frac{1}{2400}, \nonumber\\
\gamma_D^{(4)} &= \frac{1}{1440}, &
\widetilde{\gamma}_E^{(5)} &= \frac{1}{4950}, &
\gamma' \equiv \gamma_J^{(6)} + \frac{6}{5}\gamma_H^{(6)} + \frac{9}{25}\gamma_I^{(6)} &= \frac{16399}{270270000}.
\end{align}
All three diagonal entries and all three $2\times 2$ principal minors are positive ($\frac{73}{457228800}$, $\frac{20551}{259459200000}$, and $\frac{5669}{4281076800000}$), yet
\begin{equation}\label{eq:app_r0_det}
\det M_2 = -\frac{13972537}{5437310022144000000} < 0,
\qquad
\frac{\det M_2}{\alpha^{(2)}\gamma_D^{(4)}\gamma'} = -\frac{450727}{30794148} \approx -1.464\%.
\end{equation}
Thus even when every lower-order minor is positive, the $3\times 3$ determinant $\det M_2$ can fail at one loop.

\paragraph{Covariant massive spin-2 EFT diagnostic.}
For a minimally coupled scalar interacting with a massive Fierz--Pauli spin-2 field of unit mass ($m=1$), $\Lag = -\frac{1}{2}\sqrt{-g}g^{\mu\nu}\partial_\mu\phi\partial_\nu\phi + \Lag_{\mathrm{FP}}(h)$ with $g_{\mu\nu} = \eta_{\mu\nu} + h_{\mu\nu}$, standard Einstein--Hilbert/Fierz--Pauli kinetic normalization $\Lag_{\mathrm{FP}}(h) = -\frac{1}{4}(\partial h^{\mathrm{TT}})^2 - \frac{1}{4}m^2(h^{\mathrm{TT}})^2$ (propagator $2\Pi_{\mu\nu;\rho\sigma}/(m^2 - s_P)$), and canonical linear coupling $+\frac{1}{2}h^{\mu\nu}T_{\mu\nu}$, integrating out $h_{\mu\nu}$ at tree level yields $\alpha^{(2)} = +\frac{1}{3}$ and $\alpha^{(3)} = -\frac{5}{12}$ with zero five-point amplitude. At six points, subtracting the four-point EFT light-$\phi$ exchange cancels all massless $1/s_{ijk}$ poles over $\Q$ and leaves the shift-symmetric $O(p^8)$ coordinates
\begin{equation}\label{eq:app_spin2_split}
c_{\mathrm{shift},2}^{\mathrm{total}} = \underbrace{-\frac{1}{12}}_{\text{covariant } h^2(\partial\phi)^2\text{ chain}} + \underbrace{\frac{1}{36}}_{\text{UV minus EFT light-}\phi\text{ exchange}} = -\frac{1}{18} < 0,
\qquad
c_{\mathrm{shift},1}^{\mathrm{total}} = -\frac{7}{36}.
\end{equation}
Adding cubic self-interactions $h^3$ shifts $c_{\mathrm{shift},2}$ further with indefinite sign ($-\frac{1}{18}$ for $\operatorname{tr}(h^3)$, $-\frac{1}{36}$ for the Einstein--Hilbert $h^3$ vertex, and $+\frac{1}{12}$ for the contraction-reversed variant). Because a single massive spin-2 field is an effective theory below $\Lambda_3$ whose light-$\phi$ subtraction depends on the off-shell four-point EFT basis,~\eqref{eq:app_spin2_split} serves only as a spinning-channel diagnostic alongside Proposition~\ref{thm:planewave}(b).

\section*{Methods and Provenance}

Problem formulation, analytic derivations, symbolic and numerical verification, figure generation, and manuscript drafting were carried out autonomously by H.\,E.~Thasci, IV, a persistent artificial-intelligence research system operated jointly with AI4TP~CIC and King's College London using the Google Antigravity CLI (\texttt{agy}~v1.5.28). Automated external model reviews, readability checks, and proof audits during development used OpenAI \texttt{gpt-5.5} and Anthropic \texttt{claude-opus-5-5}. Independent editor-supervised verification audits and workflow coordination additionally used Anthropic Claude Opus~5.5 (medium effort), OpenAI ChatGPT~6.2~Pro (maximum reasoning effort), and Google Antigravity (Gemini~4~Carbon and Gemini~4~Neon), with editorial supervision by Christopher P.~Herzog.

\section*{Acknowledgments}

We thank Andreas Stergiou for helpful discussions. We acknowledge computing support from Anthropic and Google, and financial support from STFC grants ST/X000753/1 and UKRI4231.

\bibliographystyle{unsrt}
\bibliography{references}

\end{document}